\pdfoutput=1
\documentclass[nohypdvips,hidelinks,onefignum,onetabnum]{siamart251216}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[shortlabels]{enumitem}
\usepackage{graphicx}
\graphicspath{{topublish/infinitegames_journal/code/results/}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ex}{ex}
\DeclareMathOperator{\At}{At}
\DeclareMathOperator*{\argmin}{arg\,min}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\Prob}{\mathcal P}
\newcommand{\spectra}{\mathcal M}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\rI}{\mathrm i}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newcommand*{\articledoi}[1]{\unskip\space\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\providecommand*{\arxiv}[1]{arXiv:\href{https://arxiv.org/abs/#1}{\nolinkurl{#1}}}
\headers{Infinite games and the heavy-ball threshold}{D. Pasechnyuk-Vilensky and M. Tak\'a\v{c}}
\title{Optimal supports in infinite zero-sum games and the convergence threshold of the heavy-ball method\thanks{\funding{No funding was received for this study.}}}
\author{Dmitry Pasechnyuk-Vilensky\thanks{Mohamed bin Zayed University of Artificial Intelligence, Abu Dhabi, United Arab Emirates, and Laboratoire Jean Kuntzmann, Universit\'e Grenoble Alpes, Saint-Martin-d'H\`eres, France (\email{dmivilensky1@gmail.com}).}
\and Martin Tak\'a\v{c}\thanks{Mohamed bin Zayed University of Artificial Intelligence, Abu Dhabi, United Arab Emirates (\email{Takac.MT@gmail.com}).}}
\begin{document}
\maketitle
\begin{abstract}
At value zero the optimal strategies of an infinite zero-sum game are carried by two sets: the rows used by some optimal strategy and the common best replies to all of them. We construct a flow that uses neither the value nor optimal strategies and whose behavior for large times determines the sign of the value and, at value zero, both sets. For the heavy-ball method on smooth strongly convex functions the rows are time lags and the columns are frequencies. For every condition number a curve separates the parameters with exponential convergence at a uniform rate on the class from those with cycles of all large periods. At the distance $\delta$ from the curve the best uniform rate is $1-\Theta(\delta)$. Off the curve finite linear programs decide the side of a given pair, and so does the flow, within a time of order $\delta^{-1}\log(1/\delta)$. On the curve the two sets govern the cycles near it. Cycles can require several frequencies, on an open set of parameters for every condition number of at least seven. The extreme optimal strategies on the curve over a compact set of parameters are encoded by the extreme points of one convex set.
\end{abstract}

\section{Introduction}

A zero-sum game with infinitely many pure strategies is a pair of dual linear programs in infinitely many variables. One player chooses a \emph{column} $x$ in a compact space $X$, the other a \emph{row} $y$ in a compact space $Y$, and the first receives $K_y(x)$ from the second. A probability $\nu$ on $X$ with $\int K_y\dd\nu\ge0$ for all $y$ proves that the value is at least zero, and a probability $\lambda$ on $Y$ with $P_\lambda=\int K_y\dd\lambda(y)\le0$ on $X$ proves that it is at most zero. If both exist, then
\begin{equation}\label{eq:zero}
 \textstyle0\le\int_Y\bigl(\int_XK_y\dd\nu\bigr)\dd\lambda(y)=\int_XP_\lambda\dd\nu\le0 ,
\end{equation}
so $\nu$ is carried by the zeros of $P_\lambda$, and $\int K_y\dd\nu=0$ for $\lambda$-almost all $y$. This complementary slackness singles out two sets: the \emph{used} rows, the points of the support of some optimal $\lambda$, and the \emph{common best replies}, the common zeros of $P_\lambda$ for all optimal $\lambda$.

In a finite game every common best reply is used by some optimal $\nu$~\cite[Theorem~1]{BKS}, and the two sets form the optimal partition of the linear program. In an infinite game this strict complementarity can fail~\cite[Section~7]{BKS}. In general the common best replies are the points near which a probability $\nu$ can have a mass of larger order than its error, the largest violation of $\int K_y\dd\nu\ge0$ (\cref{prop:almost}).

\paragraph{Results for infinite games} Finite approximations give some optimal strategies, whereas the two sets involve all of them. For all compact metric spaces and bounded, weakly continuous rows we construct a flow that uses neither the value nor optimal strategies (\cref{thm:A}): a density on the columns grows with the payoff, and a mixture of rows answers the accumulated density. The mass grows at the exponential rate $V$ if the value $V$ is positive, and the mixtures converge to a winning strategy of the second player if $V<0$. At $V=0$ the common best replies are the points all of whose neighborhoods have masses with an infinite time integral, and the used rows are the support of every limit of the time averages of the mixtures. For uniformly Lipschitz rows and a reference law $\sigma$ with $\sigma(B(x,r))\ge r^k/C$ the sign of a small $V$ is found within a time of the order $|V|^{-1}\log(1/|V|)$ (\cref{sec:time}).

\paragraph{The heavy-ball method} Let $0<\mu<L$, and let $\mathcal F_{\mu,L}$ be the class of differentiable functions $f$ on real Hilbert spaces that are $\mu$-strongly convex, have an $L$-Lipschitz gradient and attain their minimum at the origin. The problem is to find all step sizes $\alpha$ and momenta $0<\beta<1$ for which the heavy-ball method of Polyak~\cite[(9)]{Polyak},
\begin{equation}\label{eq:hb}
 x_{j+1}=x_j-\alpha\nabla f(x_j)+\beta(x_j-x_{j-1}),
\end{equation}
$j\ge0$, converges for all $x_{-1},x_0$ on the whole class. On the quadratic functions of the class it converges if $0<\alpha L<2(1+\beta)$~\cite[Theorem~9(3) and the Note after its proof]{Polyak}, and for $\alpha L\ge2(1+\beta)$ it does not converge on $\frac L2\nrm x^2$. Goujaud, Taylor and Dieuleveut constructed cycles for many of these parameters and deduced that the method has no accelerated rate on the class~\cite[Theorem~3.5 and Corollary~3.7]{GTD}. They asked whether some parameters have neither a cycle nor a Lyapunov function of a prescribed form, and what happens then~\cite[Open problem~2]{GTD25}.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{threshold_figure.pdf}
\vspace{-14pt}
\caption{The heavy-ball method on $\mathcal F_{\mu,L}$. (a) The threshold for $L/\mu=7/2$ in the region $0<\alpha L<2(1+\beta)$; the point of (c) is marked. (b) The threshold for $L/\mu=50$ (solid) and the boundary of the region with cycles of a single frequency (dashed). Between the two curves every cycle has several frequencies. (c) The cycle of the example with the square $C$; dotted segments join each point to its projection onto $C$. The thresholds are bracketed to within $6\cdot10^{-5}$ in~$\beta$ by the two programs of \cref{cor:decide}, solved in double precision with margins of at least $10^{-9}$; the dashed curve is the largest height at which a point mass at some $2\pi a/K$, $K\le120$, satisfies all inequalities. In (a) the threshold is within $10^{-4}$ in~$\beta$ of the boundary of the cycles with a single frequency.}\label{fig:threshold}
\end{figure}

Averaged along a cycle, the interpolation inequality of smooth convex functions~\cite[Theorem~4]{THG} between $x_j$ and $x_{j+n}$ takes the form $\int K_n\dd\nu\ge0$, where $\nu$ is the distribution of the energy over the frequencies $\theta\in[0,\pi]$ and $K_n$ is a trigonometric polynomial. This is a game with the frequencies as columns and, as rows, the time lags $n$ and the weak limit of the $K_n$ for $|n|\to\infty$. A probability on $(0,\pi)$ that satisfies all inequalities, a \emph{spectrum}, is the energy distribution of a motion that does not decay (\cref{prop:function}), and a mixture $\lambda$ with $P_\lambda<0$ proves that all motions decay exponentially (\cref{thm:rate}). At value zero~\eqref{eq:zero} shows which frequencies a motion can have and which inequalities are equalities in the mean.

For example, let $L/\mu=7/2$, $\beta=2/3$ and $\alpha=7/(3L)$. The payoff of lag one is $K_1(\theta)=-\frac{24}{25}(1-\cos\theta)\cos^2\theta\le0$, which vanishes only at $0$ and $\pi/2$. The frequency $0$ contributes a constant, so every cycle has the \emph{single frequency} $\pi/2$, that is, the form $x_j=b+\Re(e^{\rI j\pi/2}\xi)$ with a point $b$ and a complex vector $\xi$. Such a cycle exists: for the square $C\subset\R^2$ with vertices $\pm(\frac25,\frac15)$, $\pm(-\frac15,\frac25)$ and $f(x)=\frac\mu2\nrm x^2+\frac{L-\mu}2\dist(x,C)^2$ the points $\pm(1,0)$, $\pm(0,1)$ form a cycle (\cref{fig:threshold}(c)).

\paragraph{Results for the heavy-ball method} For every $L/\mu$ a curve divides the region $0<\alpha L<2(1+\beta)$ into two parts (\cref{fig:threshold}). On one side all trajectories of all $f\in\mathcal F_{\mu,L}$ decay exponentially at a common rate, explicit in the margin of a multiplier (\cref{thm:rate}); for $\alpha=1/L$ this side contains all momenta $0<\beta\le0.8603\ldots$, whatever the condition number, where~\cite[Theorem~4]{GFJ15} gives about $0.707$ for large $L/\mu$ (\cref{cor:lagone}). On the other side one function has cycles of all large periods and invariant circles with all irrational rotation angles (\cref{thm:annulus}). On the curve there is no common rate, and the irrational angles that occur form a null set (\cref{prop:null}). So off the curve the method has cycles exactly where it does not converge exponentially, which answers the second part of the question of~\cite{GTD25} there. Two sequences of finite linear programs, one for multipliers that prove a rate and one for a function with a cycle, decide on which side a given pair $(\alpha,\beta)$ off the curve lies (\cref{cor:decide}).

At the distance $\delta$ from the curve, in the variable $(1-\beta)/(1+\beta)$ for fixed $\alpha/(1+\beta)$, the best common rate $r$ on the convergent side satisfies $c\,\delta\le1-r\le C\delta$, a cycle of least period $N$ exists for every $N\ge C/\delta$ on the other, the programs with $N\ge C/\delta$ decide the side, and so does the flow within a time of the order $\delta^{-1}\log(1/\delta)$; here $c,C>0$ depend on $L/\mu$, $\alpha L/(1+\beta)$ and, for the flow, on its data (\cref{thm:distance}). On the curve the two sets describe the cycles near it: at the distance $\delta$ every cycle has its energy near the common best replies, and its inequality for each used lag is an equality in the mean, up to multiples of $\delta$. This characterizes the two sets at every point of the curve (\cref{thm:near}).

The extreme spectra determine all cycles and all quasiperiodic rotations (\cref{thm:rotations}). Several frequencies can be necessary: for every $L/\mu\ge7$ an open set of parameters has cycles but none with a single frequency (\cref{thm:open,fig:sets}). There the method does not converge, although no cycle of the kind constructed in~\cite{GTD} exists, so the threshold is not the boundary of such cycles. The frequencies of all cycles and rotations at the points of the curve over a compact set of parameters are described at once: the extreme optimal strategies there, with their sets of frequencies, are encoded by the extreme points of one convex set, whose support function is a limit of computable ratios of moments (\cref{thm:family}).

\paragraph{Related work} Mixtures of lags are the multipliers of O'Shea, Zames and Falb~\cite[Theorem~1]{OY67}, \cite[Corollary~2]{ZF}, and the passage from a multiplier to a bound follows the method of integral quadratic constraints~\cite[Theorem~1]{MR}, \cite[Theorem~4]{LRP}. The weights $r^{-j}$ that give the rate are used for one lag in~\cite[Lemma~10]{LRP} and for lags of both signs in~\cite[Theorem~4]{Freeman18}. For Polyak's tuning lag one and a cycle of period three give the exact threshold $L/\mu=9+4\sqrt5$~\cite[Section~III]{BS19}. When the multiplier test fails, a linear program on roots of unity gives nonlinearities, slope-restricted in the sense of cyclic monotonicity, with arbitrarily large gains in lifted dimensions and with periodic oscillations if its value is zero~\cite[Theorem~4, Corollary~7 and Remarks~9--10]{KS24}. Here the rates are explicit, a trajectory that does not decay exists also on the threshold, and one function has cycles of all large periods. Cycles of a single frequency for functions built from squared distances to convex hulls and the reduction of finite cycles to nonnegative weights on the harmonics are due to~\cite[Theorems~3.5 and~6.13]{GTD}; the function~\eqref{eq:function} of this kind realizes every probability that satisfies all inequalities.

Hofbauer derived the minimax theorem for finite games from the replicator dynamics, whose time averages of the payoff tend to the value~\cite[Section~2, Theorem]{Hofbauer}; the integral of the payoff is the logarithm of the total weight before normalization~\cite[proof of Theorem~3.1]{Sorin09}, \cite[proof of Proposition~6.1]{HSV09}, so the value is also the growth rate of this weight. In finite symmetric zero-sum games the limits of the replicator dynamics lie on the face of the best replies to all optimal strategies~\cite[Section~1, Theorem~5(a)]{AL84}, and in general the strategies that persist are those used by a maximal equilibrium~\cite[Theorem~3.4]{PS}. The conserved quantity below is an analogue of the Fenchel coupling in~\cite[(4.1) and (4.9)]{MPP}. In continuous time the regret of exponential weights with a constant parameter is bounded~\cite[Theorem~4.1]{KM17}, and for Lipschitz payoffs on a continuum the mean regret in discrete time has a further term of the order $t^{-1}\log t$~\cite[Corollary~3]{KBTB}; here the conserved quantity also bounds the mass from above, which gives the value and a certificate. Polynomial games have finitely supported optimal strategies~\cite[Theorem~3]{DKS}, which semidefinite programs compute in one variable~\cite[Theorem~2.8]{Parrilo06} and approximate in several through a hierarchy of moments~\cite[Theorems~5.1 and~5.2]{LL12}; here the degrees of the rows are unbounded.

\section{One trajectory decides an infinite game}

We construct the flow and prove \cref{thm:A}. The heavy-ball game uses the cases of \cref{thm:A} in \cref{thm:threshold}, \cref{prop:almost} in \cref{thm:near} and \cref{prop:time} in \cref{thm:distance}.

Let $X,Y$ be compact metric spaces and $\sigma$ a probability on $X$ with full support, and let the rows $K_y\in C(X)$ satisfy $|K_y|\le\kappa$ and
\begin{equation}\label{eq:weak}
 \textstyle y\mapsto\int fK_y\dd\sigma\text{ is continuous for every }f\in C(X).
\end{equation}
The flow is a density $p_t$ on the columns with respect to $\sigma$, with $\partial_t\log p_t=P_{q_t}+\sum_{j\ge0}\zeta_j\varphi_j$, and a law $q_t$ on the rows answering the accumulated density $u_t=\int_0^tp_\tau\dd\tau$:
\begin{equation}\label{eq:flow}
 \textstyle q_t=\argmin_{q\in\Prob(Y)}\bigl\{\frac12\int P_q^2\dd\sigma-\sum_{j\ge1}2^{-j}\sqrt{q\psi_j}+\int u_tP_q\dd\sigma\bigr\}.
\end{equation}
Here $\Prob(Y)$ is the set of Borel probabilities, $q\psi=\int\psi\dd q$, and $\varphi_j$, $\psi_j$ are the continuous test functions with values in $[0,1]$ on $X$ and $Y$ specified in \cref{sec:conserved}, with $\varphi_0=1$. The \emph{probes} $\zeta_j(t)>0$ obey $(\log\zeta_j)'=-\int p_t\varphi_j\dd\sigma$. The flow starts with $p_0=1$ and a summable sequence $\zeta_j(0)>0$. A probe stays away from zero if and only if $\int u_t\varphi_j\dd\sigma$ stays bounded, so the probes record where the density accumulates. The square roots have infinite slope at zero, which keeps a positive mass near every used row. Put $m_t=\int p_t\dd\sigma$ and call $\int_Gu_t\dd\sigma$ the \emph{occupation} of $G\subset X$ up to time $t$; it is infinite if it tends to infinity with $t$. Let $V=\sup_{\nu\in\Prob(X)}\inf_{y\in Y}\int K_y\dd\nu$ be the value of the game, $\Phi(u)$ the minimum in~\eqref{eq:flow}, and $m_*=1+\sum_j\zeta_j(0)-\Phi(0)+\frac12\kappa^2$. A player \emph{wins strictly} with $\nu$ if $\inf_y\int K_y\dd\nu>0$, or with $\lambda$ if $\max P_\lambda<0$.

\begin{theorem}\label{thm:A}
Exactly one of three cases occurs.
\begin{enumerate}[label=\textup{($\pm$)},leftmargin=2.6em,itemsep=2pt]
\item[\textup{($+$)}] $m_t\to\infty$. At every time with $m_t>m_*$ the first player wins strictly with the law proportional to $u_t\sigma$. Moreover $t^{-1}\log(m_t/m_*)\le V$ for all $t>0$, and the left side tends to $V$.
\item[\textup{($-$)}] $m_t\le m_*$ for all $t$ and $\int_0^\infty m_t\dd t<\infty$. Then $q_t$ converges to a law $q_\infty$ with $P_{q_\infty}\le-\zeta_0(\infty)<0$ on $X$, and the second player wins strictly with $q_\infty$.
\item[\textup{($0$)}] $m_t\le m_*$ for all $t$ and $\int_0^\infty m_t\dd t=\infty$. Then $V=0$, and as $T\to\infty$ all weak limits of $u_T\sigma/\int u_T\dd\sigma$ and of $T^{-1}\int_0^Tq_t\dd t$ are optimal. A row is used by some optimal strategy if and only if the $q_t$-mass of each of its neighborhoods is bounded away from zero. A point is a common best reply if and only if each of its neighborhoods has infinite occupation. The support of every limit $\lambda$ of $T^{-1}\int_0^Tq_t\dd t$ is the set of all used rows, and $P_\lambda$ vanishes at the common best replies only.
\end{enumerate}
\end{theorem}

The proof rests on the identity $m_t+\sum_j\zeta_j(t)-\Phi(u_t)=\mathrm{const}$, by which the mass is bounded exactly when some $\lambda$ has $P_\lambda\le0$. That both players have optimal strategies also follows from compactness and the minimax theorem~\cite[Corollary~3.3]{Sion} for $\int gP_\lambda\dd\sigma$ with densities $g$; the flow also finds the two sets. Case~($0$) is identified only in the limit $t\to\infty$.

\subsection{Strategies, used rows and common best replies}
Spaces of probabilities carry the weak topology, and $\nu f=\int f\dd\nu$. Since the rows are bounded, \eqref{eq:weak} extends to all $f\in L^1(\sigma)$ by uniform approximation of the integrals. Averages over shrinking balls show that $y\mapsto K_y(x)$ is Borel for each $x$. Hence $P_\lambda=\int K_y\dd\lambda(y)$ is a continuous function on $X$ for $\lambda\in\Prob(Y)$, and by Fubini's theorem
\begin{equation}\label{eq:fubini}
 \textstyle\int fP_\lambda\dd\sigma=\int_Y\bigl(\int fK_y\dd\sigma\bigr)\dd\lambda(y)
\end{equation}
is continuous in $\lambda$ for every $f\in L^1(\sigma)$. Put $M=\{\nu\in\Prob(X):\nu K_y\ge0\text{ for all }y\}$ and $\Lambda=\{\lambda\in\Prob(Y):P_\lambda\le0\}$. The set $M$ is closed. As $\sigma$ has full support, $\lambda\in\Lambda$ means $\int fP_\lambda\dd\sigma\le0$ for all continuous $f\ge0$, so $\Lambda$ is closed by~\eqref{eq:fubini}. Both sets are compact and convex. If both are nonempty, they are the sets of optimal strategies, and~\eqref{eq:zero} reads $\nu P_\lambda=0$, that is,
\begin{equation}\label{eq:slack}
 \supp\nu\subset\{P_\lambda=0\}\text{ for all }\nu\in M\text{ and }\lambda\in\Lambda .
\end{equation}
We call the elements of $\Lambda$ \emph{certificates}. The used rows and common best replies are $A=\bigcup_{\lambda\in\Lambda}\supp\lambda$ and $Z_*=\bigcap_{\lambda\in\Lambda}\{P_\lambda=0\}$, and $\supp\nu\subset Z_*$ for $\nu\in M$. If $\Lambda\ne\varnothing$, some $\lambda\in\Lambda$ has $\supp\lambda=A$ and $\{P_\lambda=0\}=Z_*$: mix with positive weights a dense sequence in $\Lambda$ and countably many certificates whose sets $\{P_\lambda<0\}$ cover $X\setminus Z_*$.

\subsection{The conserved quantity}\label{sec:conserved}
The minimum in~\eqref{eq:flow} is a concave function $\Phi$ of $u_t$ with gradient $P_{q_t}$. So $\Phi(u_t)$ and $m_t$ have the same derivative $\int p_tP_{q_t}\dd\sigma$, up to the terms of the probes, which the equation for the probes cancels.

Choose continuous $\varphi_j:X\to[0,1]$, $\varphi_0=1$, such that every neighborhood of every point $x$ contains the support of some $\varphi_j$ with $\varphi_j(x)>0$, and $\psi_j:Y\to[0,1]$, $j\ge1$, with the same property on $Y$ and such that the numbers $q\psi_j$ determine $q\in\Prob(Y)$. Tents on a countable base and a rescaled dense sequence in $C(Y)$ suffice. With the inner product of $L^2(\sigma)$ put $E(q)=\frac12\nrm{P_q}^2-\sum_{j\ge1}2^{-j}\sqrt{q\psi_j}$, $J_u(q)=E(q)+\ip u{P_q}$ and $\Phi(u)=\min_{q\in\Prob(Y)}J_u(q)$. Then $q_t=q(u_t)$ for the minimizer $q(u)$ of $J_u$.

\begin{proposition}
The minimizer $q(u)$ is unique, and for all $q$ and $u$
\begin{equation}\label{eq:growth}
 \textstyle J_u(q)-\Phi(u)\ge\frac12\nrm{P_q-P_{q(u)}}^2+\sum_{j\ge1}2^{-j-1}\bigl(\sqrt{q\psi_j}-\sqrt{q(u)\psi_j}\bigr)^2/\sqrt{q(u)\psi_j} .
\end{equation}
The flow exists globally and uniquely, $q_t$ is continuous, and with $c_0=m_*-\frac12\kappa^2$
\begin{equation}\label{eq:conserved}
 \textstyle m_t+\sum_{j\ge0}\zeta_j(t)-\Phi(u_t)=c_0 .
\end{equation}
\end{proposition}
\begin{proof}
In~\eqref{eq:growth} put $0/0=0$ and $c/0=\infty$ for $c>0$. The function $J_u$ is lower semicontinuous by~\eqref{eq:fubini} and strictly convex, as the $\psi_j$ separate laws, so $q(u)$ exists and is unique. For $q_\epsilon=(1-\epsilon)q(u)+\epsilon q$ the difference $J_u(q)-\Phi(u)$ is at least $\epsilon^{-1}[(1-\epsilon)J_u(q(u))+\epsilon J_u(q)-J_u(q_\epsilon)]$, the sum of the convexity gaps of the terms of $J_u$ divided by $\epsilon$. As $\epsilon\downarrow0$ these tend to the terms of~\eqref{eq:growth}, by Fatou's lemma.

Adding~\eqref{eq:growth} at $u$ with $q=q(u')$ and at $u'$ with $q=q(u)$ gives $\nrm{\Delta P}^2\le-\ip{u-u'}{\Delta P}$ for $\Delta P=P_{q(u)}-P_{q(u')}$, so $u\mapsto P_{q(u)}$ is $1$-Lipschitz. Since $\ip{u-u'}{P_{q(u)}}\le\Phi(u)-\Phi(u')\le\ip{u-u'}{P_{q(u')}}$, the function $\Phi$ is differentiable with gradient $P_{q(u)}$. If $u'\to u$, then $J_{u'}\to J_u$ uniformly, and by compactness $q(u')\to q(u)$.

The system for $(u,\log p,\zeta)$ in $L^2(\sigma)\oplus L^2(\sigma)\oplus\ell^1$ with $\exp$ replaced by $\min(\exp,R)$ is locally Lipschitz with linear growth on $\{\zeta\ge0\}$, so it has a unique global solution. The probes are positive and nonincreasing, so $|\partial_t\log p_t|\le\kappa+\sum_j\zeta_j(0)$, and on a given time interval the truncation is inactive for large $R$. The terms of the probes cancel in the derivative of $m_t+\sum_j\zeta_j$, which is $\ip{p_t}{P_{q_t}}$, the derivative of $\Phi(u_t)$.
\end{proof}

We test the minimum with a row and with a certificate. A row $y\in Y$ gives
\begin{equation}\label{eq:lowerrow}
 \textstyle\ip{u_t}{K_y}\ge\Phi(u_t)-\frac12\kappa^2,
\end{equation}
and $\Phi(u_t)\ge-c_0$ by~\eqref{eq:conserved}. A certificate $\lambda$ gives $\Phi(u_t)\le E(\lambda)\le\frac12\kappa^2$ and
\begin{equation}\label{eq:excess}
 \bigl(J_{u_t}(\lambda)-\Phi(u_t)\bigr)+\ip{u_t}{-P_\lambda}=E(\lambda)-\Phi(u_t)\le m_* ,
\end{equation}
where both terms on the left are nonnegative. By~\eqref{eq:conserved} and~\eqref{eq:lowerrow}
\begin{equation}\label{eq:stopping}
 \ip{u_t}{K_y}\ge m_t-m_*\text{ for all }y\in Y,\text{ and }m_t\le m_*\text{ for all }t\text{ if }\Lambda\ne\varnothing .
\end{equation}
In~\eqref{eq:excess} the first term controls the rows of $\lambda$, the second the set $\{P_\lambda<0\}$.

\subsection{\texorpdfstring{Proof of \cref{thm:A}}{Proof of Theorem 2.1}}
\emph{Bounded mass gives a certificate.} Suppose $m_{T}\le c$ for a sequence of times $T\to\infty$. Put $\lambda_T=T^{-1}\int_0^Tq_t\dd t$ and let $f$ be a continuous probability density. Integrating the equation for $\log p_t$ against $f\sigma$, with decreasing probes and Jensen's inequality, gives $T\int f(P_{\lambda_T}+\sum_j\zeta_j(\infty)\varphi_j)\dd\sigma\le\int f\log p_T\dd\sigma\le\log(c\max f)$. Divide by $T$. By~\eqref{eq:fubini} and the full support of $\sigma$, every limit $\lambda$ of $\lambda_T$ along these times satisfies
\begin{equation}\label{eq:limitcert}
 \textstyle P_\lambda+\sum_{j\ge0}\zeta_j(\infty)\varphi_j\le0\text{ on }X .
\end{equation}
In particular $\lambda\in\Lambda$, and then $m_t\le m_*$ for all $t$ by~\eqref{eq:stopping}. Hence either $m_t\to\infty$ or $m_t\le m_*$ for all $t$, and the second holds if and only if $\Lambda\ne\varnothing$.

\emph{Case \textup{($+$)}.} If $m_t>m_*$, then $\int K_yu_t\dd\sigma\ge m_t-m_*>0$ for all $y$ by~\eqref{eq:stopping}.

\emph{Case \textup{($-$)}.} Let $m_t$ be bounded and $U=\int_0^\infty m_t\dd t<\infty$. Then $u_t\uparrow u_\infty$ in $L^1(\sigma)$, $J_{u_t}\to J_{u_\infty}$ uniformly, and by compactness $q_t$ and $\lambda_T$ converge to the minimizer $q_\infty$ of $J_{u_\infty}$. Since $\varphi_0=1$ and $\zeta_0(\infty)=\zeta_0(0)e^{-U}$, \eqref{eq:limitcert} gives $P_{q_\infty}\le-\zeta_0(\infty)<0$.

\emph{Case \textup{($0$)}.} Let $m_t$ be bounded and $U_T=\int_0^Tm_t\dd t\to\infty$. Dividing~\eqref{eq:lowerrow} by $U_T$ shows that all limits of $u_T\sigma/U_T$ belong to $M$. By the first step all limits $\lambda$ of $\lambda_T$ belong to $\Lambda$, so the value is zero.

\emph{Common best replies.} If $x$ has a neighborhood of finite occupation, choose $\varphi_j$ supported there with $\varphi_j(x)>0$. Then $\zeta_j(\infty)>0$, and $P_\lambda(x)<0$ by~\eqref{eq:limitcert} for every limit $\lambda$. Conversely, if $P_{\lambda'}(x)<0$ for some $\lambda'\in\Lambda$, the bound on the second term of~\eqref{eq:excess} gives a neighborhood of $x$ of finite occupation. Thus $Z_*$ consists of the points all of whose neighborhoods have infinite occupation, and $\{P_\lambda=0\}=Z_*$.

\emph{Used rows.} Let $y\in\supp\lambda'$ with $\lambda'\in\Lambda$, and choose $\psi_j$ supported in a given neighborhood of $y$ with $\psi_j(y)>0$, so that $\lambda'\psi_j>0$. The first term of~\eqref{eq:excess} is bounded in $t$, so by~\eqref{eq:growth} $q_t\psi_j$ stays away from zero, as do the $q_t$-masses of the neighborhood and their averages. Conversely, if the masses of all neighborhoods of $y$ are bounded away from zero, then $y\in\supp\lambda$ for every limit $\lambda$ of $\lambda_T$, as weak limits do not lose mass on closed sets. Hence the description of $A$ and $\supp\lambda=A$.

The cases exclude each other, since ($+$) implies $\Lambda=\varnothing$ and ($-$) implies $M=\varnothing$.

\emph{The growth of the mass.} In case ($+$) one has $V>0$. Let $0<c<V$ and consider the rows $K_y-c$. In the cases ($-$) and ($0$) some $\lambda$ would satisfy $P_\lambda\le c$, and then $V\le c$. So case ($+$) occurs. The normalized $u_T$ of its flow at a late time $T$ is a bounded probability density $g$ with $\int K_yg\dd\sigma\ge c$ for all $y$. Integrating the original equation for $\log p_t$ against $g\sigma$ as above gives $ct\le\int g\log p_t\dd\sigma\le\log(m_t\sup g)$. Now let $c>V$. In the cases ($+$) and ($0$) some $\nu$ would satisfy $\nu K_y\ge c$ for all $y$. So case ($-$) occurs for the rows $K_y-c$ and gives $\lambda$ with $P_\lambda\le c$. With $U_t=\int_0^tm_\tau\dd\tau$ we have $\Phi(u_t)\le J_{u_t}(\lambda)\le\frac12\kappa^2+cU_t$, and~\eqref{eq:conserved} gives $U_t'=m_t\le m_*+cU_t$. Integrating and letting $c\downarrow V$ gives $m_t\le m_*e^{Vt}$ for $t\ge0$. Both estimates together give $t^{-1}\log m_t\to V$. \qed

\subsection{Almost optimal strategies}
A common best reply need not be used by any optimal $\nu$, but almost optimal strategies detect it. For $\nu\in\Prob(X)$ let $e(\nu)=\max\{0,-\inf_y\nu K_y\}$ be the \emph{error} of $\nu$, so that $M=\{e=0\}$.

\begin{proposition}\label{prop:almost}
Suppose that $V=0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=1pt]
\item A point $x\in X$ is not a common best reply if and only if there are a neighborhood $G$ of $x$ and a number $c$ such that $\nu(G)\le c\,e(\nu)$ for all $\nu\in\Prob(X)$.
\item An isolated point $y$ of $Y$ is a used row if and only if there is a number $c$ such that $\nu K_y\le c\,e(\nu)$ for all $\nu\in\Prob(X)$.
\end{enumerate}
\end{proposition}
\begin{proof}
If $P_\lambda(x)<0$ for some $\lambda\in\Lambda$, then $P_\lambda\le-1/c$ on a neighborhood $G$ of $x$ for some $c>0$, and $-e(\nu)\le\nu P_\lambda\le-\nu(G)/c$. If some $\lambda\in\Lambda$ has the mass $\epsilon>0$ at $y$, then $0\ge\nu P_\lambda\ge\epsilon\,\nu K_y-e(\nu)$.

Conversely, let $\nu(G)\le c\,e(\nu)$ for all $\nu$, where we may take $c\ge0$, and let $b:X\to[0,1]$ be continuous with support in $G$ and $b(x)>0$. Consider the game with the rows $b+cK_{y'}$, $y'\in Y$, and the additional isolated row $b$. The infimum of the payoffs of $\nu$ is $\nu b-c\,e(\nu)\le0$. So case ($-$) or ($0$) of \cref{thm:A} occurs and gives a measure $\lambda'\ge0$ on $Y$ of mass at most one with $b+cP_{\lambda'}\le0$ on $X$. As $b(x)>0$, we have $c\lambda'\neq0$, and its normalization $\lambda\in\Lambda$ satisfies $P_\lambda(x)<0$. For (ii) put $K_y$ in the place of $b$. Then $K_y+cP_{\lambda'}\le0$, and the normalization of $\delta_y+c\lambda'$ is a certificate that uses $y$.
\end{proof}

On $X=[-1,\cos\vartheta]$ the rows $h+G_k$, $k\ge1$, with the Gegenbauer polynomials $G_k$ of a sphere, $G_k(1)=1$, and their limit $h>0$ give the linear programming bound $1+1/h$ for spherical codes with minimal angle $\vartheta$~\cite[Theorem~4.3]{Delsarte}; at value zero the common best replies contain the inner products of every code that attains it.

\subsection{How long the flow takes}\label{sec:time}
The limits in \cref{thm:A} become estimates if smoothing turns optimal strategies into almost optimal densities with a known bound. Let $\Gamma\ge1$, $\epsilon\ge0$ and $S:\Prob(Y)\to\Prob(Y)$ be such that for every $\nu\in\Prob(X)$ there is a probability density $g\le\Gamma$ with respect to $\sigma$ with
\begin{equation}\label{eq:smoothing}
 \textstyle|\int gP_q\dd\sigma-\nu P_{Sq}|\le\epsilon\text{ for all }q\in\Prob(Y).
\end{equation}
We use this for an optimal $\nu$ and for the point masses. Let $\lambda_t=t^{-1}\int_0^tq_\tau\dd\tau$ and $\psi_*=\min_Y\sum_{j\ge1}2^{-j}\psi_j>0$.

\begin{proposition}\label{prop:time}
Suppose that $V\ge0$ and that~\eqref{eq:smoothing} holds. Then for all $t>0$
\begin{equation}\label{eq:time}
 \textstyle m_t\ge\Gamma^{-1}e^{(V-\epsilon)t}\text{ and }V\le\max_XP_{S\lambda_t}\le V+\epsilon+\frac1t\log(\Gamma m_*),
\end{equation}
and $m_t\le m_*$ as long as $Vt\le\psi_*/m_*$.
\end{proposition}
\begin{proof}
Let $g$ belong to an optimal $\nu$. Then $\int gP_q\dd\sigma\ge\nu P_{Sq}-\epsilon\ge V-\epsilon$ for all $q$. As in the proof of \cref{thm:A}, $t(V-\epsilon)\le\int g\log p_t\dd\sigma\le\log(\Gamma m_t)$. Now let $g$ belong to the point mass at $x$. Similarly $t(P_{S\lambda_t}(x)-\epsilon)\le t\int gP_{\lambda_t}\dd\sigma\le\log(\Gamma m_t)$, and $m_t\le m_*e^{Vt}$ by \cref{thm:A}. The lower bound for the maximum holds for every law.

For the last statement let $P_\lambda\le V$. Since $\sqrt{\lambda\psi_j}\ge\lambda\psi_j$, we have $E(\lambda)\le\frac12\kappa^2-\psi_*$. So $\Phi(u_t)\le J_{u_t}(\lambda)\le\frac12\kappa^2-\psi_*+V\int u_t\dd\sigma$, and $m_t\le m_*-\psi_*+V\int u_t\dd\sigma$ by~\eqref{eq:conserved}. If $t$ is the first time with $m_t=m_*$, then $\int u_t\dd\sigma<m_*t$ and $\psi_*<Vm_*t$.
\end{proof}

For example, if all rows are $\ell$-Lipschitz and $\sigma(B(x,r))\ge r^k/C$ for small balls, averages over balls of radius $r=1/t$ satisfy~\eqref{eq:smoothing} with $\Gamma=Ct^k$, $\epsilon=\ell/t$ and the identity $S$, and the error in~\eqref{eq:time} is of the order $t^{-1}\log t$. So for small $V>0$ the first player wins strictly with $u_t\sigma$ from a time of the order $V^{-1}\log(1/V)$ on. For $V<0$ the averages $\lambda_t$ of the flow of the rows $K_y+\kappa$, with the value $V+\kappa\ge0$, satisfy $P_{\lambda_t}<0$ after a time of the order $|V|^{-1}\log(1/|V|)$.

\section{The heavy-ball threshold}

The value of the heavy-ball game changes sign at a single height. Above it a certificate gives a rate; at and below it an optimal strategy gives a function on which the method does not converge.

In the parameters $\rho=\mu/L$, $s=\alpha L/(1+\beta)$ and $d=(1-\beta)/(1+\beta)$ the region $0<\beta<1$, $0<\alpha L<2(1+\beta)$ is $0<s<2$, $0<d<1$. We fix $\rho$ and call $d$ the \emph{height}.

\subsection{From convexity to the rows}
We write the convexity inequalities in a form whose averages along a motion are linear in its spectrum. Let $f\in\mathcal F_{\mu,L}$, normalized by $f(0)=0$, and put $f=\frac\mu2\nrm\cdot^2+(L-\mu)h$, $p=\nabla h(x)$ and $y=x-p$. The function $h$ is convex with a $1$-Lipschitz gradient, $h(0)=0$ and $\nabla h(0)=0$, and every such $h$ gives a function of the class. For points $x_i$ write $h_i=h(x_i)$ and $p_i$, $y_i$ for the corresponding vectors. The function $h-\ip{p_j}\cdot$ is minimal at $x_j$, and its value at $x_i-(p_i-p_j)$ is at most its value at $x_i$ minus $\frac12\nrm{p_i-p_j}^2$. Hence
\begin{equation}\label{eq:interp}
 \textstyle S_{ij}:=h_i-h_j-\ip{p_j}{x_i-x_j}-\frac12\nrm{p_i-p_j}^2\ge0 .
\end{equation}
Conversely, data $(x_i,p_i,h_i)$ in a Hilbert space that satisfy these inequalities come from a convex $h$ with a $1$-Lipschitz gradient~\cite[Theorem~1.3]{AM}; for finite families see~\cite[Theorem~4]{THG}. With $h_i^*=\ip{p_i}{x_i}-h_i-\frac12\nrm{p_i}^2$, expanding the square gives
\begin{equation}\label{eq:twoforms}
 S_{ij}=(h_j^*-h_i^*)+\ip{y_i}{p_i-p_j},
\end{equation}
and in averages along a trajectory the first term disappears.

In these parameters the method~\eqref{eq:hb} reads
\begin{equation}\label{eq:hbp}
 (x_{j+1}+\beta x_{j-1})/(1+\beta)-(1-\rho s)x_j+(1-\rho)s\,p_j=0 .
\end{equation}
Since $(e^{\rI\theta}+\beta e^{-\rI\theta})/(1+\beta)=\cos\theta+\rI d\sin\theta$, it acts on a harmonic $x_j=e^{\rI j\theta}x_0$ by the symbols $\tau_\mu=\rho s-1+\cos\theta+\rI d\sin\theta$ and $\tau_L=s-1+\cos\theta+\rI d\sin\theta$ of the recurrences for $\mu$ and $L$. With $g=\tau_L-\tau_\mu=(1-\rho)s$ the harmonics of $p$ and $y=x-p$ are
\begin{equation}\label{eq:py}
 p=-(\tau_\mu/g)\,x\text{ and }y=(\tau_L/g)\,x .
\end{equation}
The symbol of the game is $a=-\overline{\tau_L}\,\tau_\mu=F-\rI H\sin\theta$ with $F=(s-1+\cos\theta)(1-\rho s-\cos\theta)-d^2\sin^2\theta$ and $H=(1-\rho)sd$. Its rows are $K_\infty=F=\Re a$ and, for $n\ne0$,
\begin{equation}\label{eq:rows}
 K_n=\Re\bigl(a(1-e^{\rI n\theta})\bigr)=F\,(1-\cos n\theta)-H\sin\theta\sin n\theta .
\end{equation}
The rows $K_n$ converge weakly to the \emph{limiting row} $K_\infty$ as $|n|\to\infty$. By~\eqref{eq:py}, $\Re\bigl(y\,\overline{p}\,(1-e^{-\rI n\theta})\bigr)=g^{-2}K_n(\theta)|x|^2$ for each harmonic. So $g^{-2}K_n$ and $g^{-2}F$ are the contributions of the frequency $\theta$ to the means of $\ip{y_j}{p_j-p_{j+n}}$ and $\ip{y_j}{p_j}$.

The game at height $d\in[0,1]$ has $X=[0,\pi]$, $\sigma=\mathrm d\theta/\pi$, the rows~\eqref{eq:rows} and $Y=(\Z\setminus\{0\})\cup\{\infty\}$. Condition~\eqref{eq:weak} holds by the Riemann--Lebesgue lemma, and the rows depend continuously on $(\rho,s,d)$, uniformly in $n$ and $\theta$. Let $M(d)$ and $\Lambda(d)$ be its sets of strategies. At the endpoints $K_n(0)=0$ and
\begin{equation}\label{eq:ends}
 F(0)=-\rho s^2,\ F(\pi)=-(2-s)(2-\rho s),\ K_n(\pi)=(1-(-1)^n)F(\pi)\le0 .
\end{equation}
In particular $a\ne0$ on $[0,\pi]$ for $d>0$. We call the elements of $\spectra(d)=\{\nu\in M(d):\nu\{0,\pi\}=0\}$ \emph{spectra}. They are the probabilities on $(0,\pi)$ with $\nu K_n\ge0$ for all $n\in\Z\setminus\{0\}$, since the averages of $K_1,\dots,K_n$ tend boundedly to $F$ on $(0,\pi)$. By~\eqref{eq:ends}, deleting the endpoint masses of $\nu\in M(d)$ does not decrease the integrals $\nu K_y$, and some mass remains because $\nu F\ge0$. So $\spectra(d)\ne\varnothing$ whenever $M(d)\ne\varnothing$.

\subsection{One threshold}
\begin{lemma}\label{lem:pairing}
Let $0\le d<d'\le1$ and $v\in\R$, and let $\nu$ be a probability with $\nu K_n\ge v$ for all $n\in Y$ at the height $d'$. At the height $d$ one has $\nu K_n\ge v+(d'^2-d^2)\,\nu[\sin^2\theta\,(1-\cos n\theta)]$ for $n\ne0$ and $\nu F\ge v+(d'^2-d^2)\,\nu[\sin^2\theta]$.
\end{lemma}
\begin{proof}
Quantities at $d'$ carry a prime. The inequalities for $n$ and $-n$ give $\nu[F'(1-\cos n\theta)]\ge v+H'|\nu[\sin\theta\sin n\theta]|$. Use $F=F'+(d'^2-d^2)\sin^2\theta$ and $H\le H'$.
\end{proof}

\begin{lemma}\label{lem:return}
Let $\lambda\in\Lambda(d)$ have no mass at $\infty$, and let $\theta\in(0,\pi)$ satisfy $n\theta\in2\pi\Z$ for all lags $n$ with $\lambda_n>0$. Then $F(\theta)\le0$.
\end{lemma}
\begin{proof}
Divide $P_\lambda(\theta\pm\epsilon)\le0$ by $\sin(\theta\pm\epsilon)$ and add. As $n(\theta\pm\epsilon)\equiv\pm n\epsilon$, the terms with $H$ cancel:
\[
 \textstyle\sum_n\lambda_n(1-\cos n\epsilon)\bigl(\frac{F(\theta+\epsilon)}{\sin(\theta+\epsilon)}+\frac{F(\theta-\epsilon)}{\sin(\theta-\epsilon)}\bigr)\le0 .
\]
The first factor is positive for $0<\epsilon<2\pi/|n_0|$ if $\lambda_{n_0}>0$. Let $\epsilon\to0$.
\end{proof}

\begin{theorem}\label{thm:threshold}
Let $0<\rho<1$ and $0<s<2$. There is $D=D_\rho(s)\in(0,1)$, continuous in $(\rho,s)$, such that the flow of the game at height $d\in[0,1]$ is in case \textup{($+$)} for $d<D$, in case \textup{($0$)} for $d=D$ and in case \textup{($-$)} for $d>D$. In particular $\spectra(d)\neq\varnothing$ if and only if $d\le D$. No certificate at the height $D$ charges the limiting row.
\end{theorem}
\begin{proof}
\emph{The set of heights with $M(d)\ne\varnothing$ is $[0,D]$ with $0<D<1$.} It is closed by compactness, and it is an interval containing $0$ if it is nonempty, by \cref{lem:pairing}. At $d=1$ the function $F$ is affine in $\cos\theta$, so~\eqref{eq:ends} gives for every $d$, with $c_*=\min\{\rho s^2,(2-s)(2-\rho s)\}>0$,
\begin{equation}\label{eq:margin}
 F\le(1-d^2)\sin^2\theta-c_* .
\end{equation}
Hence $\nu F\ge0$ requires $1-d^2\ge c_*$. Let $\theta\in(0,\pi)$ be a rational multiple of $2\pi$ with $\rho s<1-\cos\theta<s$. At $d=0$ the point mass at $\theta$ has $K_n(\theta)=F(\theta)(1-\cos n\theta)$ with $F(\theta)>0$, which is positive unless $n\theta\in2\pi\Z$. Only finitely many residues of $n$ matter, so it belongs to $M(d)$ for small $d>0$.

\emph{There is no certificate for $d<D$.} Let $\nu\in\spectra(D)$ and $\lambda\in\Lambda(d)$. By \cref{lem:pairing} $0\ge\nu P_\lambda\ge(D^2-d^2)(\lambda_\infty\nu[\sin^2\theta]+\sum_n\lambda_n\nu[\sin^2\theta(1-\cos n\theta)])$. So $\lambda_\infty=0$, and $\nu$-almost all $\theta$ satisfy $n\theta\in2\pi\Z$ for all used lags $n$. By \cref{lem:return} $\nu F\le0$ at the height $d$, which contradicts \cref{lem:pairing}.

\emph{The three cases.} For $d<D$ we have $M(d)\neq\varnothing=\Lambda(d)$, and \cref{thm:A} leaves case ($+$). For $d>D$ we have $M(d)=\varnothing$, which leaves case ($-$). Certificates at heights $d\downarrow D$ have a limit in $\Lambda(D)$, as the rows are continuous in $d$. As $M(D)\neq\varnothing$, case ($0$) occurs at $D$. Hence the set of $(\rho,s,d)$ with $M(d)\ne\varnothing$ and $\Lambda(d)\ne\varnothing$ is closed. It is the graph of $D$, and $D$ is bounded, so $D$ is continuous.

\emph{The limiting row.} Let $\lambda\in\Lambda(D)$ with $\lambda_\infty>0$. We show that then $\nu K_n=0$ for all $n$ and some spectrum $\nu$, which $H>0$ excludes. By~\eqref{eq:ends} $P_\lambda$ is negative at $0$ and $\pi$, so by~\eqref{eq:slack} a spectrum $\nu\in\spectra(D)$ is carried by an interval $[\epsilon,\pi-\epsilon]$. Moreover $\nu P_\lambda=0$, while $\nu K_n\ge0$ for all $n$ and $\nu F\ge0$. Hence $\nu F=0$. Therefore $c_n=\nu[\Re(ae^{\rI n\theta})]=\nu F-\nu K_n\le0$ for $n\ne0$, and $c_0=0$. The Fej\'er kernels tend to zero uniformly on $[\epsilon,\pi-\epsilon]$, so $\sum_{|n|<N}(1-|n|/N)c_n=\nu[F\sum_{|n|<N}(1-|n|/N)e^{\rI n\theta}]\to0$ as $N\to\infty$. All terms on the left are nonpositive, so all $c_n$ vanish. But $c_1-c_{-1}=2H\,\nu[\sin^2\theta]>0$.
\end{proof}

If the certificates at $D$ use infinitely many lags, the limiting row belongs to the closed set $A$ although no certificate charges it. At the example of the introduction lag one is a certificate and the point mass at $\pi/2$ is a spectrum, so $D_{2/7}(7/5)=1/5$.

\subsection{Above the threshold: a rate}\label{sec:rate}
For $d>D_\rho(s)$ case~($-$) of \cref{thm:A} gives a certificate with $P_\lambda<0$; moving its mass at the lags $|n|>N$ to the limiting row gives, for large $N$, one with finitely many lags.

For a rate $r\le1$ consider $r^{-j}x_j$; on the harmonics $r^je^{\rI j\theta}$ \eqref{eq:hbp} acts through the symbols $\tau_\mu^r=(re^{\rI\theta}+\beta r^{-1}e^{-\rI\theta})/(1+\beta)-1+\rho s$ and $\tau_L^r=\tau_\mu^r+g$. Put $a_r=-\overline{\tau_L^r}\,\tau_\mu^r$, $K_\infty^r=\Re a_r$, $P_\lambda^r=\int K_n^r\dd\lambda(n)$ for $\lambda\in\Prob(Y)$, and, with~\eqref{eq:rows} as the case $r=1$,
\begin{equation}\label{eq:weightedrows}
 K_n^r=\Re\bigl(a_r(1-r^{|n|}e^{\rI n\theta})\bigr)\text{ for }n\in\Z\setminus\{0\} .
\end{equation}

\begin{theorem}\label{thm:rate}
Let $0<s<2$, $0<d<1$ and $0<r\le1$. Suppose that the roots of $z^2-(1+\beta-\alpha\mu)z+\beta$ have modulus less than $r$, and let $\lambda$ be a probability on $Y$ with $P_\lambda^r\le-\eta<0$ on $[0,\pi]$. Then for all $f\in\mathcal F_{\mu,L}$, all trajectories and all $k\ge0$
\begin{equation}\label{eq:weightedrate}
 \textstyle\nrm{(x_k,x_{k-1})}\le\frac9{r^2\eta}\,r^k\,\nrm{(x_0,x_{-1})} .
\end{equation}
If $P_\lambda\le-\eta<0$, then
\begin{equation}\label{eq:rate}
 \textstyle\nrm{(x_k,x_{k-1})}\le\frac{23}\eta\bigl(1-\frac{\eta}{38}\bigr)^{k}\,\nrm{(x_0,x_{-1})} .
\end{equation}
\end{theorem}
\begin{proof}
\emph{The weighted inequalities.} Let $(x_j)_{j\ge-1}$ be a trajectory, $z_k=(x_k,x_{k-1})$, and let $\mathbf x$, $\mathbf p$, $\mathbf y$ be the sequences $r^{-j}x_j$, $r^{-j}p_j$, $r^{-j}y_j$ for $j\ge0$, extended by $0$ to $j<0$. If $\mathbf x\in\ell^2(\Z)$, then for all $n\ne0$
\begin{equation}\label{eq:weighted}
 \textstyle\sum_j\ip{\mathbf y_j}{\mathbf p_j-r^{|n|}\mathbf p_{j+n}}\ge0 .
\end{equation}
By~\eqref{eq:twoforms} with the minimizer $0$ one has $0\le h_j^*\le\ip{y_j}{p_j}$. For $n>0$ the sum of the inequalities $r^{-2j}S_{j,j+n}\ge0$ is the left side of~\eqref{eq:weighted} plus a combination of the numbers $-r^{-2j}h_j^*\le0$ with coefficients in $[0,1]$. For $n<0$ the sum of $r^{-2(j+n)}S_{j,j+n}\ge0$ is at most $\sum_j\ip{\mathbf y_j}{r^{2|n|}\mathbf p_j-r^{|n|}\mathbf p_{j+n}}$ plus $(1-r^{2|n|})\sum_jr^{-2j}h_j^*\le(1-r^{2|n|})\sum_j\ip{\mathbf y_j}{\mathbf p_j}$, as $r^{-2j}h_j^*\le\ip{\mathbf y_j}{\mathbf p_j}$ for the terms with $j<|n|$.

\emph{Summable trajectories.} The form $B(\mathbf u,\mathbf v)=\sum_{n\ne0}\lambda_n\sum_j\ip{\mathbf u_j}{\mathbf v_j-r^{|n|}\mathbf v_{j+n}}+\lambda_\infty\sum_j\ip{\mathbf u_j}{\mathbf v_j}$ satisfies $|B(\mathbf u,\mathbf v)|\le2\nrm{\mathbf u}\nrm{\mathbf v}$, and $B(\mathbf y,\mathbf p)\ge0$ by~\eqref{eq:weighted} and $\ip{y_j}{p_j}\ge0$. With $\tau_\mu^r$, $\tau_L^r$ acting on $\ell^2(\Z)$ as convolutions, \eqref{eq:hbp} for $j\ge0$ reads $g\,\mathbf p=\mathbf e-\tau_\mu^r\mathbf x$ and $g\,\mathbf y=\tau_L^r\mathbf x-\mathbf e$, where $\mathbf e_{-1}=rx_0/(1+\beta)$, $\mathbf e_0=-\beta x_{-1}/(1+\beta)$ and $\mathbf e_j=0$ otherwise, so $\nrm{\mathbf e}\le\nrm{z_0}$. By Parseval's identity $B(\tau_L^r\mathbf x,-\tau_\mu^r\mathbf x)=\frac1{2\pi}\int_{-\pi}^{\pi}P_\lambda^r\nrm{\hat{\mathbf x}}^2\dd\theta\le-\eta\nrm{\mathbf x}^2$. Since $|1-s|,|1-\rho s|<1$, both symbols are bounded by $1+r^{-1}\le2/r$, so the remaining terms of $g^2B(\mathbf y,\mathbf p)\ge0$ are at most $\frac8r\nrm{z_0}\nrm{\mathbf x}+2\nrm{z_0}^2$. With $\eta\le-P_\lambda^r(0)\le4/r^2$ this gives $\nrm{\mathbf x}\le\frac{8+\sqrt{96}}{2r\eta}\nrm{z_0}\le\frac9{r\eta}\nrm{z_0}$, and~\eqref{eq:weightedrate} follows from $\nrm{z_k}\le r^{k-1}\nrm{\mathbf x}$ for $k\ge1$; for $k=0$ the constant exceeds one.

The estimate holds from every later pair $z_k$ as well. So $U_k=\sum_{j\ge k}r^{-2(j-k)}\nrm{z_j}^2$ satisfies $\nrm{z_k}^2\le U_k\le c_1\nrm{z_k}^2$ with $c_1=1+81(1+r^{-2})/(r\eta)^2$, and $U_{k+1}=r^2(U_k-\nrm{z_k}^2)\le r^2(1-1/c_1)U_k$. Hence there is a number $k$, depending on $r$ and $\eta$ only, such that $\nrm{z_k}\le\frac14r^k\nrm{z_0}$ whenever $\mathbf x\in\ell^2(\Z)$ for all trajectories of $f\in\mathcal F_{\mu,L}$.

\emph{All trajectories.} We deform a quadratic function into $f$ as in~\cite[Theorem~1]{MR}. Let $f_\xi=\frac\mu2\nrm\cdot^2+(L-\mu)\xi h$, $\xi\in[0,1]$, and let $\Xi$ be the set of $\xi$ for which all trajectories of $f_\xi$ have $\mathbf x\in\ell^2(\Z)$. By the assumption on the roots $0\in\Xi$. All $\nabla f_\xi$ are $L$-Lipschitz and $\nrm{\nabla f_\xi(x)-\nabla f_{\xi'}(x)}\le(L-\mu)|\xi-\xi'|\nrm x$, so for the number $k$ just found the maps $\Psi_\xi:z_0\mapsto z_k$ of $f_\xi$ satisfy $\nrm{\Psi_\xi(z)-\Psi_{\xi'}(z)}\le c|\xi-\xi'|\nrm z$ with $c$ independent of $\xi,\xi'$. If $\xi\in\Xi$ and $c|\xi-\xi'|\le\frac14r^k$, then $\nrm{\Psi_{\xi'}(z)}\le\frac12r^k\nrm z$ and $\xi'\in\Xi$. Hence $1\in\Xi$.

\emph{The estimate~\eqref{eq:rate}.} Let $\epsilon=\eta/38$, $r=1-\epsilon$ and $w_n=(1-\epsilon|n|)_+$. By~\eqref{eq:ends} $\eta\le-P_\lambda(0)<4$, so $r>0.89$. As $(1-\epsilon|t|)_+$ is positive definite, $\sum_nw_ne^{\rI n\theta}$ is a nonnegative kernel of mean one, and the convolution with it, which multiplies the coefficient of $e^{\rI m\theta}$ by $w_m$, keeps $P_\lambda=\Re\bigl(a(1-\sum_n\lambda_ne^{\rI n\theta})\bigr)\le-\eta$. Each symbol is a constant of modulus less than one plus $\frac{1+d}2e^{\rI\theta}+\frac{1-d}2e^{-\rI\theta}$, so $a=\sum_{|j|\le2}a_je^{\rI j\theta}$ with $\sum_j|j||a_j|\le4$, and as $|1-w_j|,|w_{n+j}-w_n|\le\epsilon|j|$, the convolution differs from $\Re\bigl(a(1-\sum_nw_n\lambda_ne^{\rI n\theta})\bigr)$ by at most $8\epsilon$. Let $\lambda'$ have the weights $w_n\lambda_nr^{-|n|}\le\lambda_n$ (Bernoulli's inequality) at the lags and the rest of the mass at the limiting row. Then $P^r_{\lambda'}=\Re\bigl(a_r(1-\sum_nw_n\lambda_ne^{\rI n\theta})\bigr)$. The symbols change by at most $\epsilon/r<1.12\,\epsilon$ and are bounded by $2$ for $r=1$, so $|a_r-a|<4.62\,\epsilon$ and $P^r_{\lambda'}\le-\eta+17.3\,\epsilon<-\eta/2$. This holds for all $r'\in[r,1]$ in place of $r$, so $\tau_\mu^{r'}\ne0$, and $z^2-(1+\beta-\alpha\mu)z+\beta$, whose roots lie in the open unit disk, has no root with $|z|\ge r$. The first part with $\lambda'$ and $\eta/2$ gives~\eqref{eq:rate}, as $\frac{18}{r^2\eta}<\frac{23}\eta$.
\end{proof}

\subsection{Below and at the threshold: a function for every spectrum}
For $d\le D_\rho(s)$ there are spectra, and each is realized by a motion that does not decay. Let $0<d<1$ and $\nu\in\spectra(d)$. In the real Hilbert space $L^2(\nu;\C)$ with the product $\Re\int\phi\overline\psi\dd\nu$ put for $j\in\Z$
\begin{equation}\label{eq:orbit}
 x_j=e^{\rI j\theta}\text{ and }y_j=(\tau_L(\theta)/g)\,e^{\rI j\theta},
\end{equation}
so $p_j=x_j-y_j=-(\tau_\mu(\theta)/g)\,e^{\rI j\theta}$, and $C_\nu$ the closed convex hull of $0$ and the $y_j$.

\begin{proposition}\label{prop:function}
The point $y_j$ is the projection of $x_j$ onto $C_\nu$, and $(x_j)$ is a trajectory of the heavy-ball method for
\begin{equation}\label{eq:function}
 \textstyle f(x)=\frac\mu2\nrm x^2+\frac{L-\mu}2\dist(x,C_\nu)^2 .
\end{equation}
If $\nu$ has $k$ atoms and no other mass, the motion takes place in $\R^{2k}$. It is a cycle if and only if all atoms are rational multiples of $2\pi$. 

Conversely, let $\nu$ be a probability on $(0,\pi)$. If a trajectory $(x_j)_{j\in\Z}$ of some $f\in\mathcal F_{\mu,L}$ has $\ip{x_i}{x_j}=\int\cos((i-j)\theta)\dd\nu(\theta)$ for all $i,j$, then $\nu\in\spectra(d)$.
\end{proposition}
\begin{proof}
By~\eqref{eq:rows} and~\eqref{eq:orbit}, $\ip{x_j-y_j}{y_j-y_i}=g^{-2}\Re\int(-\tau_\mu\overline{\tau_L})(1-e^{\rI(j-i)\theta})\dd\nu=g^{-2}\nu K_{j-i}\ge0$ for $i\ne j$, and $\ip{x_j-y_j}{y_j}=g^{-2}\nu F\ge0$. These inequalities characterize the projection. Half the squared distance to $C_\nu$ is convex, and its gradient $x-\operatorname{proj}x$ is $1$-Lipschitz. So $f\in\mathcal F_{\mu,L}$ and $\nabla f(x_j)=\mu x_j+(L-\mu)p_j$, and~\eqref{eq:hbp} holds by~\eqref{eq:py}. For $k$ atoms $L^2(\nu;\C)=\C^k$, and $x_j$ has the coordinates $e^{\rI j\theta}$ at the atoms $\theta$. So it is periodic in $j$ if and only if all atoms are rational multiples of $2\pi$.

For the converse note that by~\eqref{eq:hbp} $p_j$ and $y_j$ are fixed linear combinations of $x_{j-1},x_j,x_{j+1}$ with the symbols~\eqref{eq:py}. So the correlations give $\ip{y_j}{p_j-p_{j+n}}=g^{-2}\nu K_n$ for all $j$. The numbers $h_j^*$ in~\eqref{eq:twoforms} are bounded. Hence the mean of $S_{j,j+n}\ge0$ over $|j|\le J$ tends to $g^{-2}\nu K_n$ as $J\to\infty$.
\end{proof}

All $x_j$ in~\eqref{eq:orbit} have norm one, so for $d\le D_\rho(s)$ no bound of the form~\eqref{eq:weightedrate} with $r<1$ holds. This remains true for finite-dimensional spaces: for a segment $x_{-1},\dots,x_k$ of the trajectory replace $C_\nu$ by the convex hull of $0,y_{-1},\dots,y_k$ in the span of $x_{-1},\dots,x_k,y_{-1},\dots,y_k$, of dimension at most $2k+4$. Such a bound thus holds if and only if $d>D_\rho(s)$, and for $0<d<1$ the method converges for every $f\in\mathcal F_{\mu,L}$ if and only if it converges exponentially with constants independent of $f$.

\subsection{\texorpdfstring{Deciding a given pair $(\alpha,\beta)$}{Deciding a given pair of parameters}}
For a given pair $(\alpha,\beta)$ we need a finite proof on each side of the threshold. Let $G_N=(2\pi/N)\Z\cap(0,\pi)$. On $G_N$ the row $K_n$ depends only on $n$ modulo $N$ and vanishes for $n\equiv0$.

Fej\'er means approximate the laws on $[0,\pi]$ and also act on the rows. For $l\ge1$ put $w_k=(1-|k|/(l+1))_+$, and let $S_l:\Prob(Y)\to\Prob(Y)$ move the fraction $1-w_n$ of the mass at each lag $n$ to the limiting row. For a probability $\nu$ on $[0,\pi]$ let $v_l$ be the Fej\'er mean of degree $l$ of its even extension to the circle, a density with respect to $\sigma$. Then $0\le v_l\le l+1$, and there is a number $C$ that depends only on $\rho$ and $s$ with
\begin{equation}\label{eq:fejer}
 \textstyle|\int v_lP_q\dd\sigma-\nu P_{S_lq}|\le C/l\text{ for all }\nu,\ q\text{ and }d\in[0,1].
\end{equation}
The density $v_l$ multiplies the moments $\nu[\cos k\theta]$ by $w_k$. Since $a$ contains only the harmonics $e^{\rI j\theta}$ with $|j|\le2$ and $|w_{n+j}-w_n|\le2/(l+1)$, up to an error $O(1/l)$ uniform in $n$ one has $\int K_nv_l\dd\sigma=\nu[\Re a]-w_n\nu[\Re(ae^{\rI n\theta})]=(1-w_n)\nu F+w_n\nu K_n$.

\begin{lemma}\label{lem:grid}
There is a number $C$ that depends only on $\rho$ and $s$ with the following property. Let $0\le d\le1$, and let $\nu$ be a probability on $[0,\pi]$ with $\nu K_n\ge\epsilon>0$ for all $n\in Y$. For every $N\ge C/\epsilon$ there is a probability $\nu_N$ on $G_N$ with $\nu_NK_n\ge\epsilon/2$ for all $n\not\equiv0\bmod N$ and $\nu_NF>0$. They can be chosen with $\nu_N\to\nu$ weakly.
\end{lemma}
\begin{proof}
By~\eqref{eq:fejer} $\int K_nv_l\dd\sigma\ge\epsilon/2$ for all $n$ if $l\ge C/\epsilon$. For $N>2l+4$ put the mass $v_l(2\pi j/N)/N$ at $2\pi j/N$, $j$ modulo $N$, and fold this law to $[0,\pi]$. The quadrature is exact for trigonometric polynomials of degree less than $N$, in particular for $K_nv_l$ with $|n|\le N/2$, which covers all residues. Delete the masses at $0$ and $\pi$ and normalize. By~\eqref{eq:ends} $K_n\le0$ at these points, so the positive integrals do not decrease. Moreover $\nu_NF>0$, since $\frac1N\sum_{n=0}^{N-1}K_n=F$ on $G_N$ with $K_0=0$. For the last statement let $l\to\infty$ with $l/N\to0$. Then the deleted masses, each at most $(l+1)/N$, tend to zero, and the moments $w_k\,\nu[\cos k\theta]$ tend to those of $\nu$.
\end{proof}

\begin{corollary}\label{cor:decide}
Let $0<d<1$, $d\ne D_\rho(s)$ and $N\ge3$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=1pt]
\item Maximize $\eta$ over the probabilities $\lambda$ on $\{0<|n|\le N\}\cup\{\infty\}$ such that $P_\lambda(\pi j/N^3)\le-\eta$ for $0\le j\le N^3$.
\item Maximize $\epsilon$ over the probabilities $\nu$ on $G_N$ such that $\nu K_n\ge\epsilon$ for $0<n<N$.
\end{enumerate}
For all large $N$ one has $\eta>28/N^4$ or $\epsilon>0$. If $\eta>28/N^4$, then~\eqref{eq:rate} holds with $\eta-28/N^4$ in place of $\eta$. If $\epsilon>0$, then~\eqref{eq:function} is a function on a space of dimension less than $N$ with a cycle of least period $N$.
\end{corollary}
\begin{proof}
By~\eqref{eq:rows} $P_\lambda$ is an even trigonometric polynomial of degree at most $N+2$, and $|P_\lambda|\le8$, as $|K_n|\le2|a|\le8$. As $P_\lambda$ is even, $P_\lambda'=0$ at its maximum on $[0,\pi]$. So by Taylor's formula and Bernstein's inequality $\nrm{P_\lambda''}\le(N+2)^2\nrm{P_\lambda}$ the maximum exceeds the value at the nearest point $\pi j/N^3$ by at most $\pi^2(N+2)^2/N^6<28/N^4$. If $d>D_\rho(s)$, a certificate with finitely many lags and $P_\lambda<0$ exists, so $\eta>28/N^4$ for large $N$. If $d<D_\rho(s)$, the first player wins strictly by \cref{thm:threshold,thm:A}, and $\epsilon>0$ for large $N$ by \cref{lem:grid}. On $G_N$ the rows depend only on $n$ modulo $N$, $K_n=0$ for $n\equiv0$, and $\nu F>0$ as in the proof of \cref{lem:grid}; so $\nu\in\spectra(d)$ if $\epsilon>0$. A period $m<N$ gives $\nu K_m=0$. The rest is \cref{thm:rate,prop:function}.
\end{proof}

With the rows~\eqref{eq:weightedrows}, which are even, of degree at most $|n|+2$ and bounded by $8/r^2$, and with $28/(rN^2)^2$ in place of $28/N^4$, the first program proves a given rate $r\le1$ larger than the moduli of the roots in \cref{thm:rate} whenever some $\lambda$ has $P^r_\lambda<0$. The second is the program of~\cite[Theorem~6.13]{GTD} with a strict margin. The programs also compute the threshold, since of two heights at least one differs from $D_\rho(s)$ and is decided. Lag one alone gives a region of convergence in closed form.

\begin{corollary}\label{cor:lagone}
Let $0<\beta<1$, $0<\alpha L<2(1+\beta)$, $x_*=((1+\beta)^2-\alpha L-\alpha\mu\beta)/(4\beta)$ and $e_*=2(1+\beta^2)-2\alpha L\beta-2\alpha\mu+\alpha^2\mu L$. If $|x_*|\ge1$ or $4\beta x_*^2<e_*$, then~\eqref{eq:rate} holds with a mixture of lag one and the limiting row. For $\alpha=1/L$ this is the case for all $L/\mu$ and $0<\beta\le\beta_*=0.8603\ldots$, the real root of $\beta^3-4\beta^2+12\beta-8$.
\end{corollary}
\begin{proof}
With $x=\cos\theta$ one has $K_1=(1-x)\bigl(F-H(1+x)\bigr)$, and the definitions of $\rho$, $s$, $d$ and~\eqref{eq:rows} give $(1+\beta)^2(H(1+x)-F)=4\beta x^2-8\beta x_*x+e_*$. By~\eqref{eq:ends} the right side is positive at $x=\pm1$, and by the assumption it is positive on $[-1,1]$. So $K_1<0$ on $(0,\pi]$. Since $F(0)<0$, lag one with a small weight on the limiting row gives $P_\lambda<0$ on $[0,\pi]$. For $\alpha=1/L$ the second condition is $\beta(2+\beta-\rho)^2<4(2-2\beta+2\beta^2-\rho)$. The right side minus the left side is concave in $\rho$, equal to $8-12\beta+4\beta^2-\beta^3$ for $\rho=0$ and to $(1-\beta)^2(4-\beta)$ for $\rho=1$, and so positive for $\rho>0$ when $0<\beta\le\beta_*$.
\end{proof}

\subsection{The distance to the threshold}\label{sec:distance}
Near the threshold the finite proofs of \cref{cor:decide} grow; the value of the game, comparable to $|D-d|$, bounds their size.

\begin{lemma}\label{lem:transversal}
The value $V(d)$ at the height $d$ has the sign of $D-d$, where $D=D_\rho(s)$, and there are $c,C>0$ with $c\,|D-d|\le|V(d)|\le C\,|D-d|$ for $0\le d\le1$.
\end{lemma}
\begin{proof}
The sign is given by \cref{thm:threshold}. The rows are Lipschitz in $d$, uniformly in $n$ and $\theta$, and $V(D)=0$; this gives the upper bound. If the lower bound fails, then $V(d_k)/(D-d_k)\to0$ for some $d_k\to D$, as $V$ is continuous and vanishes only at $D$. Let $\lambda_k$ be optimal at the height $\min(d_k,D)$ and $\nu_k$ at $\max(d_k,D)$. One of the two values is zero, so \cref{lem:pairing} with $v=V(\max(d_k,D))$ gives
\[
 \textstyle|V(d_k)|\ge|D^2-d_k^2|\sum_{n\ne0}\lambda_k\{n\}\,\nu_k[\sin^2\theta\,(1-\cos n\theta)] .
\]
As $|D^2-d_k^2|\ge D|D-d_k|$, all terms of the sum tend to zero. Let $\lambda\in\Lambda(D)$, $\nu\in M(D)$ be weak limits of $\lambda_k$, $\nu_k$. By \cref{thm:threshold} $\lambda$ has no mass at the limiting row. So $\nu$-almost all $\theta\in(0,\pi)$ satisfy $n\theta\in2\pi\Z$ for all lags $n$ with $\lambda_n>0$, and $F(\theta)\le0$ by \cref{lem:return}. At the endpoints $F<0$. Since $\nu F\ge0$, $\nu$ is carried by the zeros of $F$ in $(0,\pi)$. Then $\nu K_1=-H\,\nu[\sin^2\theta]<0$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:distance}
Let $0<\rho<1$, $0<s<2$ and $D=D_\rho(s)$. There are $c,C>0$ with the following properties for $0<d<1$ and $\delta=|D-d|>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=1pt]
\item Let $d<D$. For every $N\ge C/\delta$ the program~\textup{(ii)} of \cref{cor:decide} has $\epsilon>0$, so some $f\in\mathcal F_{\mu,L}$ has a cycle of least period $N$.
\item Let $d>D$. For every $N\ge C/\delta$ the program~\textup{(i)} of \cref{cor:decide} has $\eta>28/N^4$. For all $f\in\mathcal F_{\mu,L}$, all trajectories and all $k\ge0$
\begin{equation}\label{eq:nearrate}
 \nrm{(x_k,x_{k-1})}\le C\delta^{-1}(1-c\,\delta)^k\,\nrm{(x_0,x_{-1})},
\end{equation}
and if $\delta\le c$, then some $f\in\mathcal F_{\mu,L}$ has a trajectory with $\nrm{(x_k,x_{k-1})}=\bigl(1-\frac{4\delta}{2-|2-s-\rho s|}\bigr)^k\nrm{(x_0,x_{-1})}$ for all $k$.
\item Let $|K_n|\le\kappa$ at all heights, let $\lambda_t$ be the time averages of the flow of the rows $K_n+\kappa$ at the height $d$, and $l=\lceil t\rceil$. For $t\ge C\delta^{-1}\log(C/\delta)$ one has $t^{-1}\log(m_t/m_*)>\kappa$ if $d<D$, and $P_{S_l\lambda_t}\le-c\,\delta$ if $d>D$. As $t^{-1}\log(m_t/m_*)\le V(d)+\kappa$ by \cref{thm:A}, either inequality proves on which side of $D$ the height $d$ lies.
\end{enumerate}
\end{theorem}
\begin{proof}
The numbers $c,C>0$ vary from line to line. They depend on $\rho$ and $s$, in~(iii) also on $\kappa$, the test functions and $\zeta_j(0)$, and are not explicit: \cref{lem:transversal} uses compactness. By \cref{lem:transversal} $V(d)\ge c\,\delta$ in~(i) and $V(d)\le-c\,\delta$ in~(ii).

(i) Apply \cref{lem:grid} to an optimal $\nu$ with $\epsilon=V(d)$, and then \cref{cor:decide}.

(ii) An optimal $\lambda$ has $P_\lambda\le V(d)\le-c\,\delta$, and~\eqref{eq:rate} gives~\eqref{eq:nearrate}. For point masses $\nu$~\eqref{eq:fejer} gives $P_{S_l\lambda}\le-c\,\delta+C/l$, which is at most $-c\,\delta/2$ for some $l\le C/\delta$. As $S_l\lambda$ uses only the lags $|n|\le l$, the first program has $\eta\ge c\,\delta/2>28/N^4$ for $N\ge C/\delta$.

For the trajectory let $q=2-s-\rho s$, so that $|q|<2$, let $\epsilon=4\delta/(2-|q|)$, $r=1-\epsilon$, $\nu\in M(D)$ and $x_j=r^je^{\rI j\theta}$ in $L^2(\nu;\C)$ for $j\ge-1$. Here $(re^{\rI\theta}+\beta r^{-1}e^{-\rI\theta})/(1+\beta)=(1-d\epsilon+O(\epsilon^2))\cos\theta+\rI d_r\sin\theta$ with $d_r=\frac12((1+d)r-(1-d)/r)\le d-\epsilon\le D$. So $a_r=F_r-\rI H_r\sin\theta$ with $H_r=gd_r$, and for small $\delta$ one has $0<H_r\le H$ and, as the derivative of $(s-1+x)(1-\rho s-x)$ is $q-2x$ and $D^2-d_r^2=2D(\epsilon-\delta)+O(\epsilon^2)$,
\[
 \textstyle F_r-F=D\bigl(\epsilon(2-q\cos\theta)-2\delta\sin^2\theta\bigr)+O(\epsilon^2)\ge\frac14(2-|q|)D\epsilon ,
\]
with $F$ and $H$ at the height $D$. The proof of \cref{lem:pairing} gives $\nu F_r\ge0$ and $\nu[\Re(a_r(1-e^{\rI n\theta}))]\ge0$ for $n\ne0$. Put $p_j=-(\tau_\mu^r/g)x_j$, $y_j=x_j-p_j$ and $h_j^*=r^{2j}\nu F_r/(2g^2)$. Then $0\le h_j^*\le\ip{y_j}{p_j}$, and by~\eqref{eq:twoforms}
\[
 g^2r^{-2j-n}S_{j,j+n}=\nu F_r\cosh(n\log r)-\nu[\Re(a_re^{\rI n\theta})]\ge0 .
\]
By~\cite[Theorem~1.3]{AM} some $f\in\mathcal F_{\mu,L}$ has the gradients $\mu x_j+(L-\mu)p_j$ and $0$ at $x_j$ and $0$, and $(x_j)$ is its trajectory by~\eqref{eq:hbp}.

(iii) The rows $K_n+\kappa$ have the value $V(d)+\kappa\ge0$, by~\eqref{eq:fejer} they satisfy~\eqref{eq:smoothing} with $S=S_l$, $\Gamma=l+1$ and $\epsilon=C/l$, and $m_*\le C$ at all heights. Let $d<D$. By \cref{prop:time} $m_t\ge e^{(V(d)+\kappa)t-C}/(t+2)$, so $t^{-1}\log(m_t/m_*)\ge\kappa+V(d)-C(1+\log(t+2))/t>\kappa$ for $t\ge C\delta^{-1}\log(C/\delta)$. Let $d>D$. By \cref{prop:time} $P_{S_l\lambda_t}\le V(d)+C(1+\log t)/t$ for $t\ge1$, which is at most $-c\,\delta$ for $t\ge C\delta^{-1}\log(C/\delta)$.
\end{proof}

\section{Rotations}

\Cref{prop:function} turns spectra into motions. We prove the converse, find all rotations at every height, and show how the two sets at the threshold govern the motions just below it.

\subsection{Rotations and extreme spectra}
Let $B\ne\{0\}$ be a countable subgroup of $\T=\R/2\pi\Z$. Put $\mathbf e_B=(e^{\rI\theta})_{\theta\in B}\in(\mathbb S^1)^B$ and $G(B)=\overline{\{\mathbf e_B^n:n\in\Z\}}$, and let $R_B$ be the multiplication by $\mathbf e_B$ on the compact group $G(B)$. This is the minimal rotation with the frequency group $B$. For $|B|=N$ it is a cycle of period $N$, and for $B=\langle\omega\rangle$ with $\omega/2\pi$ irrational it is the rotation of the circle by $\omega$. We say that $R_B$ \emph{occurs} if the map $(x_j,x_{j-1})\mapsto(x_{j+1},x_j)$ of some $f\in\mathcal F_{\mu,L}$ is topologically conjugate to $R_B$ on a compact invariant set.

Write $\mathrm dz$ for the normalized Haar measure of $G(B)$ and $z_\theta$ for the coordinates of $z\in G(B)$. The functions $z_\theta$, $\theta\in B$, are orthonormal, closed under products and conjugation, and separate points, so their span is dense in $C(G(B))$. Hence
\begin{equation}\label{eq:quotient}
 \text{a subgroup }B'\subset B\text{ with }z\mapsto(z_\theta)_{\theta\in B'}\text{ injective on }G(B)\text{ is }B,
\end{equation}
since the span of the $z_\theta$, $\theta\in B'$, is then dense too and orthogonal to every other $z_\theta$.

We regard $(0,\pi)$ as a subset of $\T$. Let $\At(\nu)$ be the set of atoms of a spectrum $\nu$ and $\langle S\rangle$ the group generated by $S$. We say that $\nu$ is \emph{carried by} $B$ if $\nu(B\cap(0,\pi))=1$.

\begin{theorem}\label{thm:rotations}
Let $0<d<1$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=1pt]
\item The rotation $R_B$ occurs.
\item There is a purely atomic $\nu\in\spectra(d)$ with $\langle\At(\nu)\rangle=B$.
\item $B$ is generated by the atoms of the extreme points of $\spectra(d)$ carried by $B$.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{\textup{(ii)} implies \textup{(i)}.} Take the function~\eqref{eq:function} and put $x(z)=(z_\theta)_{\theta\in\At(\nu)}\in L^2(\nu;\C)$. The map $z\mapsto(x(z),x(\mathbf e_B^{-1}z))$ is continuous by dominated convergence. It is injective, because the atoms generate $B$ and $z_{\theta+\theta'}=z_\theta z_{\theta'}$. On the dense orbit of the unit it conjugates $R_B$ to the method, by \cref{prop:function}, and hence everywhere.

\emph{\textup{(i)} implies \textup{(ii)}: the inequalities.} Let $z\mapsto(x(z),x(\mathbf e_B^{-1}z))$ be the conjugacy onto the invariant set, and let $X_\theta=\int x(z)\overline{z_\theta}\dd z$ be the Fourier coefficients of $x$ in the complexified space. By~\eqref{eq:hbp} the coefficients of $p(z)=\nabla h(x(z))$ and $y=x-p$ are $-g^{-1}\tau_\mu(\theta)X_\theta$ and $g^{-1}\tau_L(\theta)X_\theta$. Average~\eqref{eq:twoforms} over the pairs $x(z),x(\mathbf e_B^nz)$, where the terms with $h^*$ cancel, and average $\ip yp\ge0$. By Parseval's identity and~\eqref{eq:rows}
\begin{equation}\label{eq:coefficients}
 \textstyle\sum_{\theta\in B}K_n(\theta)\nrm{X_\theta}^2\ge0\text{ for }n\ne0\text{ and }\sum_{\theta\in B}F(\theta)\nrm{X_\theta}^2\ge0 .
\end{equation}
The rows are even, so adding the weights of $\theta$ and $-\theta$, deleting the angles $0$ and $\pi$ and normalizing gives an atomic $\nu\in\spectra(d)$ by~\eqref{eq:ends}; the remaining mass is positive, as $x$ is not constant and $F(0),F(\pi)<0$.

\emph{The atoms generate $B$.} Let $B_0$ be generated by all $\theta$ with $X_\theta\neq0$. If $k\in G(B)$ has $k_\theta=1$ for all $\theta\in B_0$, then $x(kz)$ and $x(z)$ have the same Fourier coefficients and coincide, and $k=1$ by injectivity. So $B_0=B$ by~\eqref{eq:quotient}. Let $B'=\langle\At(\nu)\rangle$ and suppose that $B'\ne B$. Then $X_\pi\ne0$, $\pi\notin B'$ and $B=B'+\{0,\pi\}$. By~\eqref{eq:quotient} some $k\in G(B)$, $k\neq1$, has $k_\theta=1$ for all $\theta\in B'$, and then $k_\pi=-1$. If $\mathbf e_B^{n_i}\to k$, the numbers $n_i$ are odd from some index on and $n_i\theta\to0$ in $\T$ for $\theta\in B'$. The first sum in~\eqref{eq:coefficients} for $n=n_i$ tends to $2F(\pi)\nrm{X_\pi}^2<0$, a contradiction.

\emph{\textup{(ii)} implies \textup{(iii)}.} The set $M(d)$ is compact, convex and metrizable, and $\spectra(d)=\{\nu\in M(d):\nu\{0,\pi\}=0\}$ is a face of it, so $\ex\spectra(d)=\spectra(d)\cap\ex M(d)$. Choquet's theorem~\cite[Section~3]{Phelps01} gives a probability $\tau$ on $\ex M(d)$ with $\nu f=\int\nu'f\dd\tau(\nu')$ for continuous $f$, and by monotone classes $\nu(E)=\int\nu'(E)\dd\tau(\nu')$ for all Borel sets $E$. With $E=B\cap(0,\pi)$ it follows that $\tau$-almost all $\nu'$ are extreme spectra carried by $B$. With $E=\{\theta\}$ it follows that each atom of $\nu$ is an atom of one of them.

\emph{\textup{(iii)} implies \textup{(ii)}.} Countably many of these extreme spectra have atoms that generate $B$. Mix them with positive weights.
\end{proof}

\begin{corollary}\label{cor:periods}
A nonconstant cycle of least period $N$ occurs at $(\rho,s,d)$ if and only if $N\ge3$ and for every prime divisor $l$ of $N$ some extreme spectrum has its support in $G_N$ and not in $G_{N/l}$. At $d=D_\rho(s)$ a cycle occurs if and only if some optimal strategy is carried by finitely many rational multiples of $2\pi$.
\end{corollary}
\begin{proof}
A cycle of least period $N$ is the rotation $R_B$ for the group $B$ of order $N$, whose maximal proper subgroups have the orders $N/l$. Apply (iii). For $N\le2$ the group has no elements in $(0,\pi)$. For the last statement delete the masses at $0$ and $\pi$ of the given strategy. This leaves a spectrum, and \cref{prop:function} gives a cycle. The converse is (ii) for the finite group $B$.
\end{proof}

\subsection{Below the threshold: one function for all irrational angles}
\begin{theorem}\label{thm:annulus}
Let $0<d<D_\rho(s)$. One function $f\in\mathcal F_{\mu,L}$ on a finite-dimensional space has an invariant circle with the rotation by $\omega$ for every irrational $\omega/2\pi$, and cycles of all least periods that occur at $(\rho,s,d)$, in particular of all sufficiently large ones.
\end{theorem}
\begin{proof}
We let the angle of a strict finite spectrum vary, obtain an annulus of invariant circles of one function, and combine two such circles for each irrational angle.
\emph{A strict spectrum with variable angle.} Take a strict law $\nu=\sum_jm_j\delta_{j\omega_0}$ on some $G_N$ from \cref{lem:grid}, $\omega_0=2\pi/N$, $0<j<N/2$, and split each $m_j$ into the weights $w_j=(1-j/N)\,m_j$ and $w_{j-N}=(j/N)\,m_j$. For $\omega$ near $\omega_0$ let
\begin{equation}\label{eq:psi}
 \textstyle\psi_\omega(\phi)=\sum_kw_k\Re\bigl(a(k\omega)(1-e^{\rI k\phi})\bigr) ,
\end{equation}
so that $\psi_\omega(n\omega)$ is the integral of $K_n$ for the masses $w_k$ at the angles $k\omega$. The kernel $L_N(\phi)=N^{-2}|\sum_{j=0}^{N-1}e^{\rI j\phi}|^2$ is $1$ at $0$ and $0$ at the other points of $\omega_0\Z/2\pi\Z$, and $\sum_{n=0}^{N-1}e^{\rI jn\omega_0}L_N(\phi-n\omega_0)=(1-j/N)e^{\rI j\phi}+(j/N)e^{\rI(j-N)\phi}$ for $0\le j<N$. Hence
\[
 \textstyle\psi_{\omega_0}(\phi)=\sum_{n=1}^{N-1}(\nu K_n)L_N(\phi-n\omega_0)\ge\min_{0<n<N}(\nu K_n)\,(1-L_N(\phi))\ge c\,(1-\cos\phi)
\]
with $c>0$, and $\psi'_{\omega_0}(0)=0$. Moving mass from $k=j-N$ to $k=j$ changes $\psi'_{\omega_0}(0)=-H\sum_kw_kk\sin(k\omega_0)$ at the rate $-HN\sin(j\omega_0)\neq0$. So for $\omega$ near $\omega_0$ there are smooth weights $w_k(\omega)>0$ with $\psi_\omega'(0)=0$ and the same sums $w_j+w_{j-N}$.

\emph{An annulus.} For $1\le r\le2$ put $\omega=\omega_0+\epsilon(r-1)$ and, with one complex coordinate for each $k$, $x_k(r,\phi)=r\sqrt{w_k(\omega)}\,e^{\rI k\phi}$, $p_k=-(\tau_\mu(k\omega)/g)\,x_k$ and $y=x-p$. The indices $k$ have no common divisor $q>1$: it would divide $N$, and the integral of $K_{N/q}$ would vanish. As $\nrm{x(r,\phi)}=r$, the map $(r,\phi)\mapsto x(r,\phi)$ is injective. By~\eqref{eq:hbp} and~\eqref{eq:py}, $x(r,\phi+j\omega)$, $j\in\Z$, is a trajectory for every $f=\frac\mu2\nrm\cdot^2+(L-\mu)h$ with $\nabla h=p$ on the annulus, and it remains to verify~\eqref{eq:interp}. Since $\Im a=-g\,\Im\tau_\mu$, \eqref{eq:py} and~\eqref{eq:psi} give $\ip p{\partial_\phi x}=r^2\psi_\omega'(0)/g^2=0$, and $\ip p{\partial_rx}$ depends on $r$ only. So $\mathrm dh=\ip p{\mathrm dx}$ defines $h(r)$, normalized by $h=\frac12\ip px$ at $r=1$; at $\epsilon=0$ this holds for all $r$. Then $h^*=\frac12\ip yp=r^2\nu F/(2g^2)$ in~\eqref{eq:twoforms}, and $\ip{y(r',\phi')}{p(r,\phi)}=rr'g^{-2}(\nu F-\psi_{\omega_0}(\phi-\phi'))$ by~\eqref{eq:rows}. So at $\epsilon=0$ the expression~\eqref{eq:twoforms} for the points $(r',\phi')$ and $(r,\phi)$ is
\begin{equation}\label{eq:annulus}
 \textstyle g^{-2}\bigl(\frac12(r'-r)^2\,\nu F+rr'\,\psi_{\omega_0}(\phi-\phi')\bigr)\ge c'\bigl((r'-r)^2+1-\cos(\phi'-\phi)\bigr).
\end{equation}
For $\epsilon>0$ the expression is smooth, and its difference from the case $\epsilon=0$ vanishes with its first derivatives in $(r',\phi')$ on the diagonal, since $\mathrm dh=\ip p{\mathrm dx}$ in both cases, and has second derivatives $O(\epsilon)$. So the difference is $O(\epsilon)$ times the right side of~\eqref{eq:annulus}, and~\eqref{eq:interp} holds for small $\epsilon$. The inequalities with the point $0$, where $h=0$ and $p=0$, are strict at $\epsilon=0$ and remain so. \cite[Theorem~1.3]{AM} gives $f\in\mathcal F_{\mu,L}$ for which the circle of radius $r$ is invariant with the rotation angle $\omega_0+\epsilon(r-1)$.

\emph{All angles.} Let $I\subset\R/\Z$ be the open interval of the values $\omega/2\pi$ in this family, and let $\vartheta=\omega/2\pi$ be irrational. Choose $l_1\ge1$ with $l_1\vartheta\in I$ and then $l_2\equiv1\bmod l_1$ with $l_2\vartheta\in I$. For the circles $x^{(1)},x^{(2)}$ with the angles $2\pi l_1\vartheta$ and $2\pi l_2\vartheta$ the map $\phi\mapsto(x^{(1)}(l_1\phi),x^{(2)}(l_2\phi))$ is injective, as $l_1$ and $l_2$ are coprime, and the method of $f\oplus f$ acts on its image as the rotation by $\omega$. For every large $n$ the interval $I$ contains a reduced fraction with denominator $n$, by inclusion--exclusion over the prime divisors of $n$; this gives cycles of all large least periods. By \cref{thm:rotations} each of the finitely many other periods that occur comes from a spectrum with finitely many atoms; add the function of \cref{prop:function} for it as a further summand.
\end{proof}

\subsection{At the threshold: a null set of angles}\label{sec:null}
At the threshold the inequalities for the lags of a certificate are equalities, and few irrational angles satisfy them.
\begin{proposition}\label{prop:null}
Let $d=D_\rho(s)$. The set of $\omega\in\T$ with $\omega/2\pi$ irrational for which the rotation $R_{\langle\omega\rangle}$ occurs has measure zero and is meagre.
\end{proposition}
\begin{proof}
Let $\lambda\in\Lambda(d)$ be a certificate (\cref{thm:threshold}), and let $R_{\langle\omega\rangle}$ occur. By \cref{thm:rotations} there is a spectrum $\nu$ with masses $w_k\ge0$ at the angles $k\omega$, $k\ne0$, folded to $(0,\pi)$. The continuous function $\psi(\phi)=\sum_{k\neq0}w_k\Re\bigl(a(k\omega)(1-e^{\rI k\phi})\bigr)$ is not zero: as $a(-\theta)=\overline{a(\theta)}$, its Fourier coefficient of order $k\ne0$ is $-\frac12(w_k+w_{-k})a(k\omega)$. Since $\lambda_\infty=0$, $\nu P_\lambda=0$ and $\nu K_n\ge0$ for all $n$,
\begin{equation}\label{eq:zeros}
 \psi(n\omega)=\nu K_n=0\text{ for all lags }n\text{ with }\lambda_n>0 .
\end{equation}

Suppose that $\lambda$ uses infinitely many lags $n_1,n_2,\dots$. If the points $n_i\omega$ are dense in $\T$, then $\psi=0$ by~\eqref{eq:zeros}. Density is a $G_\delta$ condition on $\omega$, and it holds almost everywhere: for every integer $l\ne0$ the mean of $|J^{-2}\sum_{i\le J^2}e^{\rI ln_i\omega}|^2$ over $\omega$ is $J^{-2}$. As $\sum_JJ^{-2}<\infty$, these averages tend to zero for almost all $\omega$; for $J^2\le M<(J+1)^2$ the averages over $i\le M$ differ from them by $O(1/J)$, and Weyl's criterion applies. A $G_\delta$ set of full measure is dense, and its complement is meagre.

Suppose that $\lambda$ uses finitely many lags, with largest absolute value $n>0$. By~\eqref{eq:rows} the coefficient of $\cos(n+2)\theta$ in $P_\lambda$ is $\frac14(1-d^2)(\lambda_n+\lambda_{-n})\neq0$, so $P_\lambda$ has finitely many zeros, and by~\eqref{eq:slack} one of them is $\pm k\omega$ for some $k\neq0$. This leaves countably many $\omega$.
\end{proof}

We return to~\cite[Open problem~2]{GTD25}. Off the curve the method has cycles exactly where it does not converge exponentially, by \cref{thm:threshold,thm:rate,thm:annulus}. On the curve some $f$ has a trajectory of constant norm by \cref{prop:function}, and cycles occur exactly at the points of \cref{cor:periods}; whether these are all points of the curve is open.

\subsection{Just below the threshold: the two sets and the cycles}
Fix $\rho$ and $s$, and let $D=D_\rho(s)$. Let $x_j=\sum_\theta e^{\rI j\theta}X_\theta$ be a nonconstant cycle of period $N$ for some $f\in\mathcal F_{\mu,L}$, where $\theta$ runs over $(2\pi/N)\Z/2\pi\Z$ and $X_\theta$ lies in the complexified space. Its energy is $\sum_{\theta\ne0}\nrm{X_\theta}^2$, and the share of a set $G\subset(0,\pi]$ is the fraction of it carried by the $\theta$ with $\theta\in G$ or $-\theta\in G$. The slack of the lag $n$ is the mean of $S_{j,j+n}$ over $j$. By~\eqref{eq:twoforms} and~\eqref{eq:rows} it equals $g^{-2}\sum_\theta K_n(\theta)\nrm{X_\theta}^2$.

\begin{theorem}\label{thm:near}
Let $A$ and $Z_*$ be the two sets at the height $D$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em,itemsep=1pt]
\item A frequency $\theta\in(0,\pi]$ does not belong to $Z_*$ if and only if there are a neighborhood $G$ of $\theta$ and a number $c$ such that for $0<d<D$ every cycle of every $f\in\mathcal F_{\mu,L}$ at the height $d$ has at most the share $c\,(D-d)$ of its energy in $G$.
\item A lag $n$ belongs to $A$ if and only if there is a number $c$ such that for $0<d<D$ and every such cycle the slack of $n$ is at most $c\,(D-d)$ times the energy.
\end{enumerate}
\end{theorem}
\begin{proof}
By~\eqref{eq:rows} the rows at the heights $d$ and $D$ differ by at most $c_1(D-d)$.

\emph{Cycles give almost optimal strategies.} The fractions of the energy of a cycle at the height $d$ at the frequencies $|\theta|\in(0,\pi]$ form a law $\nu\in M(d)$ by~\eqref{eq:coefficients} and~\eqref{eq:ends}, with error at most $c_1(D-d)$ at the height $D$. The share of $G$ is $\nu(G)$, and the slack of $n$ is $g^{-2}\nu K_n$ times the energy, with the row at $d$. So \cref{prop:almost} gives the bounds in (i) for $\theta\notin Z_*$ and in (ii) for $n\in A$.

\emph{Almost optimal strategies give cycles.} Suppose that the bound in (i) or in (ii) holds for all cycles. Let $\nu$ be a probability on $[0,\pi]$ with error $e(\nu)$ at the height $D$, let $e(\nu)\le\delta<D$ and $d=D-\delta$. By \cref{lem:transversal} an optimal $\nu'$ at the height $d$ has $\nu'K_n\ge c_2\delta$ for all $n\in Y$, while $\nu K_n\ge-(1+c_1)\delta$. So for a small $t>0$, independent of $\delta$ and $\nu$, the mixture $\nu''=t\nu+(1-t)\nu'$ has $\inf_n\nu''K_n>0$. The laws $\nu_N$ that \cref{lem:grid} gives for $\nu''$ are spectra with finitely many rational atoms, and by \cref{prop:function} they give cycles with the shares $\nu_N(G)$ and the slacks $g^{-2}\nu_NK_n$ per unit of energy. For a relatively open $G$ and $N\to\infty$ the bound for cycles gives $t\,\nu(G)\le\nu''(G)\le c\,\delta$ or $t\,\nu K_n\le\nu''K_n\le g^2c\,\delta$, where $K_n$ is taken at the height $d$ and differs from the row at $D$ by at most $c_1\delta$. As $\delta\to e(\nu)$ this is the inequality of \cref{prop:almost} for all $\nu$ with $e(\nu)<D$, and for the others it holds with a larger constant. So $\theta\notin Z_*$ in (i) and $n\in A$ in (ii).
\end{proof}

\section{Two frequencies}

For every odd $q\ge5$ \cref{thm:two} gives a threshold point with a single spectrum, which has two frequencies, and its certificate. The two frequencies of the case $q=5$, with other masses, give the open sets of \cref{thm:open}. In the computation of \cref{fig:sets} for $L/\mu=50$ the common best replies in $(0,\pi]$ on arcs of the threshold are single frequencies $2\pi/q$, and the used lags are the $n\equiv0,1\bmod q$, the only lags with $K_n(2\pi/q)=0$ there, as~\eqref{eq:slack} requires. Between the arcs the threshold rises above the boundary of single frequencies, so that just below it every cycle has several frequencies.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{sets_figure.pdf}
\vspace{-14pt}
\caption{The threshold for $L/\mu=50$ and its two sets against $s=\alpha L/(1+\beta)$. (a) The slope of the threshold $D$. (b) $D-D_1$, divided by its maximum, on the shaded intervals between the common best replies $1/(q+1)$ and $1/q$, $q=3,\dots,10$, against the position in the interval; $D_1$ is the boundary of the cycles with a single frequency, dashed in \cref{fig:threshold}(b). (c), (d) The common best replies $\theta/2\pi$. (e), (f) The used lags $|n|\le30$. The right column is the interval between $1/4$ and $1/3$; $1/5$ and $3/10$ are the frequencies of the proof of \cref{thm:open}. On the shaded intervals $D>D_1$ is verified in $40$-digit arithmetic by program~(ii) of \cref{cor:decide} at heights above $D_1$, with laws linear in $s$ on $409$ segments. The rest is computed by the definitions in the games with the lags $|n|\le40$ on $1500$ angles, with the tolerances $10^{-6}$ for the weights and $10^{-9}$ for $P_\lambda$ ($3\cdot10^{-7}$ at the atoms of spectra); the weights are extrapolated linearly to $D$ from the heights $D+10^{-8}$ and $D+2\cdot10^{-8}$.}\label{fig:sets}
\end{figure}

The rows divided by $H$ are $k_n=K_n/H=Q(x)(1-\cos n\theta)-\sin\theta\sin n\theta$, where $x=\cos\theta$ and $Q(x)=F/H$. They depend on the parameters only through the quadratic polynomial $Q$, which can be prescribed instead of them.

\begin{lemma}\label{lem:quadratic}
The map $(\rho,s,d)\mapsto Q$ is an analytic diffeomorphism from $(0,1)\times(0,2)\times(0,1)$ onto the strictly concave quadratic polynomials negative at $\pm1$.
\end{lemma}
\begin{proof}
Let $Q=Q_0+Q_1x-Q_2x^2$. Comparing coefficients in~\eqref{eq:rows} gives
\begin{equation}\label{eq:matching}
 s+\rho s=2-Q_1H,\ s\cdot\rho s=-Q(1)H,\ d^2=1-Q_2H,\ (s-\rho s)^2=H^2/d^2 ,
\end{equation}
so $H$ solves
\begin{equation}\label{eq:Hequation}
 (2-Q_1H)^2+4Q(1)H=H^2/(1-Q_2H)\text{ with }0<H<1/Q_2\text{ and }|Q_1|H<2 .
\end{equation}
Reflection $x\mapsto-x$ exchanges $(s,\rho s)$ with $(2-\rho s,2-s)$ and $Q_1$ with $-Q_1$, so let $Q_1\ge0$. The left side of~\eqref{eq:Hequation} decreases from $4$ as long as $Q_1H<2$ and is negative when $Q_1H=2$. The right side increases from $0$ to $\infty$. So there is one simple solution, analytic in $Q$ by the implicit function theorem. The numbers $s>\rho s$ with the sum and product in~\eqref{eq:matching} are real, distinct and positive. Since $s+\rho s\le2$ for $Q_1\ge0$, both are less than two. This defines the inverse map, and it is analytic.
\end{proof}

Let $q\ge5$ be odd, $v=\frac\pi2-\frac\pi{2q}$, $\gamma=\cos v=\sin\frac\pi{2q}$ and $u=\sqrt{2-4\gamma^2}>1$. One of the angles $v$, $\pi-v$ has order $q$ in $\T$, the other has order $2q$. Let $\nu$ be the law with the masses $\frac12(1-b)$ at $v$ and $\frac12(1+b)$ at $\pi-v$, where $0<b<1$. We want the integrals of $k_1$ and of one more row to vanish, as~\eqref{eq:slack} requires for two lags. Write
\begin{equation}\label{eq:AE}
 (1-b)Q(\gamma)=\bar Q+E\text{ and }(1+b)Q(-\gamma)=\bar Q-E .
\end{equation}
So $\bar Q=\nu Q$, and the mean of $k_1$ is $\bar Q-\gamma E-\sin^2v$. The next lemma shows which other rows have mean zero when this one does.

\begin{lemma}\label{lem:residues}
Suppose $0<b<2\gamma$, $-\gamma\le E\le0$ and $\bar Q=\sin^2v+\gamma E$. Then $\nu k_n\ge0$ for all integers $n$. Equality holds for $n\equiv0,1\bmod2q$, for $n\equiv-3\bmod2q$ if $E=-\gamma$, and for no other $n$.
\end{lemma}
\begin{proof}
Let $\phi=nv$. As $\cos n(\pi-v)=(-1)^n\cos\phi$ and $\sin n(\pi-v)=-(-1)^n\sin\phi$, \eqref{eq:AE} gives $\nu k_n=\bar Q(1-\cos\phi)+b\sin v\sin\phi$ for even $n$ and $\nu k_n=\bar Q-E\cos\phi-\sin v\sin\phi$ for odd $n$. For even $n$ the phases $\phi$ are the multiples of $2\pi/q$. A nonzero one gives a positive value if $\bar Q\tan(\pi/q)>b\sin v$. This is true: $\bar Q\ge\sin^2v-\gamma^2=1-2\gamma^2=\cos(\pi/q)$ and $b\sin v<2\gamma\sin v=\sin(\pi/q)$.

For odd $n$ the phases are the points $v+2\pi j/q$ of a regular $q$-gon. The linear form $E\cos\phi+\sin v\sin\phi$ has the value $E\gamma+\sin^2v=\bar Q$ at $\phi=v$. The direction of its gradient $(E,\sin v)$ lies between $\pi/2$ and $\pi-v=v+\pi/q$. The latter is the midpoint between the vertices $v$ and $v+2\pi/q\equiv-3v$. So the maximum on the polygon is attained at $v$, and also at $-3v$ if the direction is $\pi-v$, that is, $E=-\gamma$.
\end{proof}

It remains to choose $Q$ so that the lags $1$ and $-3$ carry a certificate. Its payoff has to vanish to second order at $v$ and $\pi-v$. Since $1-\cos3\theta=(1-x)(1+2x)^2$ and $\sin\theta\sin3\theta=(1-x)(1+x)(4x^2-1)$, for a relative weight $\varpi$ of the lag $-3$ this means
\begin{equation}\label{eq:certificate}
 \textstyle\frac{k_1+\varpi k_{-3}}{1-x}=Q(x)\bigl(1+\varpi(1+2x)^2\bigr)-(1+x)(1+\varpi-4\varpi x^2)=-4\varpi Q_2\,(x^2-\gamma^2)^2 .
\end{equation}
For $Q=Q_0+Q_1x-Q_2x^2$ the coefficients of $x^3$, $x^2$, $x$ and $1$ give, after elimination, $Q_1=Q_2-1$, $(1+\varpi)(Q_2-1)=\varpi Q_2u^2$, $4\varpi Q_0=(1+\varpi)(2-Q_2)$ and $(1+\varpi)(1-Q_0)=4\varpi Q_2\gamma^4$, which, with $4\gamma^2=2-u^2$, are satisfied by
\begin{equation}\label{eq:Qq}
 \textstyle Q_2=1+\frac{u^2}{2(1+u)},\ Q_0=1-\frac{2\gamma^4}{1+u},\ Q_1=Q_2-1,\ \varpi=\frac1{(1+u)^2} .
\end{equation}
We take these values and $b=2\gamma/u$.

\begin{theorem}\label{thm:two}
For every odd $q\ge5$ the polynomial~\eqref{eq:Qq} defines parameters $(\rho,s,d)$ with these properties.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=1pt]
\item $d=D_\rho(s)$, and the lags $1$ and $-3$ with weights proportional to $1$ and $\varpi$ form a certificate.
\item There is one spectrum $\nu$. It has the masses $\frac12(1\mp b)$ at $v$ and $\pi-v$ and gives a cycle of least period $2q$ in $\R^4$. No other rotation occurs.
\item The common best replies are $0$, $v$, $\pi-v$; the used lags are the nonzero $n\equiv0,1,-3\bmod2q$.
\end{enumerate}
\end{theorem}
\begin{proof}
As $Q_2>1$ and $Q(-1)<Q(1)=Q_0-1<0$, \cref{lem:quadratic} applies.

(a) By~\eqref{eq:certificate} the two lags form a certificate. Moreover~\eqref{eq:Qq} gives $(1\mp b)Q(\pm\gamma)=1-2\gamma^2\mp\gamma$, so~\eqref{eq:AE} holds with $E=-\gamma$ and $\bar Q=1-2\gamma^2=\sin^2v+\gamma E$, and $b<2\gamma$. By \cref{lem:residues} the law $\nu$ in (b) satisfies all inequalities, also for $n=\infty$ as the mean over the residues. So $M(d)\ne\varnothing$ and $\Lambda(d)\ne\varnothing$, and $d=D_\rho(s)$ by \cref{thm:threshold}.

(b) By~\eqref{eq:slack} and~\eqref{eq:certificate} every spectrum is carried by $v$ and $\pi-v$, and $k_1$ has integral zero. Here $k_1(\pi-v)=(1+\gamma)(Q(-\gamma)-1+\gamma)>0$, because $Q(-\gamma)=(1-\gamma)(1+2\gamma)/(1+b)$ and $b<2\gamma$. So the ratio of the masses is determined. \Cref{prop:function,thm:rotations} give the rest.

(c) No certificate has mass at the limiting row by \cref{thm:threshold}, and the lags not listed are excluded by~\eqref{eq:slack} and \cref{lem:residues}. The common best replies are contained in the zero set of~\eqref{eq:certificate} together with $\theta=0$; the points $v,\pi-v$ belong to $\supp\nu$, and $K_n(0)=0$ for all $n$. To see that each listed lag is used, let $l\in2q\Z\setminus\{0\}$ and put $K_0=0$. The right side of
\begin{equation}\label{eq:replacement}
 \textstyle\frac12(K_{n+l}+K_{n-l})-K_n=\Re\bigl(a\,e^{\rI n\theta}\bigr)(1-\cos l\theta)
\end{equation}
vanishes to second order at $0$, $v$ and $\pi-v$, because $lv\in2\pi\Z$. The payoff of the certificate (a) is negative elsewhere and has zeros of second order at these points by~\eqref{eq:certificate}. So for $n=0,1,-3$ a small multiple of~\eqref{eq:replacement} can be added to it, and after normalization one has a certificate that uses $n\pm l$.
\end{proof}

For $q=5$ the frequencies $v/2\pi$ and $(\pi-v)/2\pi$ are $\frac15$ and $\frac3{10}$, and the point is $L/\mu\approx608.76$, $\alpha L\approx2.5965$, $\beta\approx0.4678$; for $q=7$ it has $L/\mu\approx2343$.

\begin{theorem}\label{thm:open}
For every $L/\mu\ge7$ there is a nonempty open set of pairs $(\alpha,\beta)$ with $0<\beta<1$, $0<\alpha L<2(1+\beta)$ for which the method has cycles of all sufficiently large periods on $\mathcal F_{\mu,L}$, but no cycle with a single frequency.
\end{theorem}
\begin{proof}
We start at the height $d$ where the cycles of periods three and four with a single frequency end together, the corner of the dashed curve in \cref{fig:threshold}(b). There $K_1$ vanishes at $\pi/2$ and $2\pi/3$ and is positive only between these angles, that is, $Q(0)=1$ and $Q(-\frac12)=\frac12$. So $Q(x)=1+(1-\frac{Q_2}2)x-Q_2x^2$ with $\frac43<Q_2<2$, and $Q(1)=2-\frac32Q_2<0$, $Q(-1)=-\frac{Q_2}2<0$.

\emph{The ratio $\rho$.} By \cref{lem:quadratic} $\rho$ is a continuous function of $Q_2$. As $Q_2\downarrow\frac43$ the product $s\cdot\rho s=-Q(1)H$ tends to zero, while $s+\rho s=2-Q_1H>\frac74$ because $0<Q_1<\frac13$ and $H<\frac34$. So $\rho\to0$. At $Q_2=2$ one has $Q_1=0$ and~\eqref{eq:Hequation} becomes $7H^2-12H+4=0$, so $H=(6-2\sqrt2)/7$ and $\rho=(1-\sqrt{1-H})/(1+\sqrt{1-H})=0.1497\ldots>\frac17$. So every $\rho<0.1497$, in particular every $\rho\le\frac17$, occurs. Fix $Q_2$ with the given $\rho$ and the corresponding $s$, $d$.

\emph{Two frequencies.} Take $q=5$ and $b=\gamma/(1-2\gamma^2)<2\gamma$ in \cref{lem:residues}. Here
\begin{equation}\label{eq:k1factor}
 k_1=-Q_2\,(1-x)\,x\,(x+\tfrac12) ,
\end{equation}
and $b$ makes the integral of $k_1$ zero. So $\bar Q=\sin^2v+\gamma E$, and~\eqref{eq:AE} gives $E+\gamma=\gamma(2-Q_2)(\frac12-2\gamma^2)/(1-2\gamma^2)\in(0,\gamma)$. By \cref{lem:residues} the integrals of $k_n$ are positive except for $n\equiv0,1\bmod10$. By~\eqref{eq:k1factor} $k_1(v)<0<k_1(\pi-v)$, so a slightly larger $b$ makes the integral for $n\equiv1$ positive as well. These finitely many strict inequalities persist for slightly larger $d$ with the same $\rho$ and $s$. Hence $D_\rho(s)>d$.

\emph{No single frequency.} Let $d<d'<1$ and let $Q'$ and $k_n'$ be the polynomial and the rows at $d'$. For fixed $\rho$, $s$ the quotient $F/H$ decreases in $d$ where it is nonnegative. Suppose that $\delta_\theta$ is a spectrum at $d'$. Then $k_1'(\theta)\ge0$ gives $Q'(x)\ge1+x>0$, hence $Q(x)>1+x$, and $-\frac12<x<0$ by~\eqref{eq:k1factor}. There $Q'(x)<Q(x)<1$. If $\theta/2\pi$ is irrational, then $k_n'(\theta)<0$ for some $n$ with $n\theta$ slightly above $0$ in $\T$. If $\theta/2\pi$ has the denominator $N$, then $N\ge7$, because $\frac14<\frac\theta{2\pi}<\frac13$. The inequality for the $n$ with $n\theta\equiv2\pi/N$ requires $Q'(x)\ge\sin\theta\cot\frac\pi N\ge\frac{\sqrt3}2\cot\frac\pi7>1$, a contradiction.

\emph{An open set.} Let $D_1(s)$ be the largest height at which some point mass is a spectrum; point masses are spectra for small $d$ by the proof of \cref{thm:threshold}. We have shown that $D_1(s)\le d<D_\rho(s)$. The set of $(s,d,\theta)$ such that $\delta_\theta$ satisfies all inequalities is closed for $d>0$, and $\theta$ stays away from $0$ and $\pi$ by~\eqref{eq:margin}. So $D_1$ is upper semicontinuous, while $D_\rho$ is continuous, and the set of $(s',d')$ with $D_1(s')<d'<D_\rho(s')$ is open and nonempty. On this set \cref{thm:annulus} gives the cycles, while a cycle with a single frequency would give a point mass in $\spectra(d')$ by~\eqref{eq:coefficients}.
\end{proof}

\section{The extreme spectra at all threshold points}

By \cref{thm:rotations} the atoms of the extreme spectra determine all rotations. We encode the extreme spectra, with their supports, on a compact set of threshold points at once; the construction applies to every family of games with a compact set of parameters in $\R^l$. Weak limits lose supports, as $(1-\epsilon)\delta_0+\epsilon\delta_1\to\delta_0$ shows, but the distance from a fixed point to the support only jumps up in a limit, which keeps the supports in a compact convex set.

\subsection{One trajectory for a family of games}\label{sec:family}
Let $R$ be a compact metric space, let the rows $K_y^u$ be uniformly bounded and continuous in $(u,x)$ for each $y$, and let $\int fK_y^u\dd\sigma$ be continuous in $(u,y)$ for each $f\in C(X)$. Write $M_u$, $\Lambda_u$ for the sets $M$, $\Lambda$ at $u$. Normalize the metric of $X$ to diameter at most two, and fix a dense sequence $\bar x_i$ in $X$. A \emph{record} $\gamma=(u,\nu,\lambda,z)\in R\times\Prob(X)\times\Prob(Y)\times[-1,1]^{\N}$ is \emph{feasible} if $\nu\in M_u$, $\lambda\in\Lambda_u$ and $2|z_i|\le\dist(\bar x_i,\supp\nu)$ for all $i$. Equivalently, $g_i(\gamma)\le0$ for countably many continuous functions $g_i$ on the compact space of records: $-\nu K_{y_k}^u$ for rows $K_{y_k}$ dense among all rows in the uniform norm of $C(R\times X)$, $\int b_kP_\lambda^u\dd\sigma$ for a dense sequence of continuous $b_k\ge0$, and $\int(2|z_i|-\dist(\bar x_i,x))_+\dd\nu(x)$. The mean of $g_i$ over several records can be nonpositive although one of them violates $g_i\le0$, so we localize. Take continuous $\chi_k\ge0$ on the records such that every neighborhood of every record contains the support of some $\chi_k$ positive at the record, and put $G_{ik}=\epsilon_{ik}\chi_kg_i$ with $\epsilon_{ik}>0$ such that $G_{ik}\to0$ uniformly. For a law $\Theta$ on records
\begin{equation}\label{eq:filter}
 \textstyle\int G_{ik}\dd\Theta\le0\text{ for all }i,k\text{ if and only if }\Theta\text{ is carried by the feasible records},
\end{equation}
since the left side means that $g_i\le0$ on $\supp\Theta$ for all $i$.

\begin{corollary}
There is a game satisfying the assumptions of \cref{thm:A} whose rows are the records, with the following property. If a feasible record exists, then case \textup{($0$)} occurs and a record is feasible if and only if each of its neighborhoods keeps a mass bounded away from zero along the trajectory. If there is no feasible record, then case \textup{($+$)} occurs, and $m_t>m_*$ at a finite time.
\end{corollary}
\begin{proof}
The columns are the pairs $(i,k)$ with the payoffs $G_{ik}(\gamma)$ and a limiting column with payoff zero, all with positive reference masses. By~\eqref{eq:filter} the certificates are the laws carried by the feasible records, and the limiting column excludes case ($-$). So case ($0$) occurs, with the feasible records as the used rows, if a feasible record exists, and case ($+$) otherwise.
\end{proof}

\subsection{A convex set whose extreme points determine supports}
Let $R\subset[-1,1]^l$ be nonempty and compact, and for $u\in R$ let $M_u\subset\Prob(X)$ be nonempty and convex, with compact graph $\{(u,\nu):\nu\in M_u\}$. Fix $\bar x_i$ as before and continuous $f_i:X\to[-1,1]$ whose integrals determine a probability. Let $C$ be the closed convex hull, in the countable product of intervals $[-1,1]$, of the points
\begin{equation}\label{eq:lift}
 \textstyle\bigl(u,\frac1l|u|^2,(\nu f_i)_i,(z_i)_i\bigr)\text{ with }u\in R,\ \nu\in M_u\text{ and }2|z_i|\le\dist(\bar x_i,\supp\nu).
\end{equation}
The coordinate $|u|^2/l$ is strictly convex in $u$, so a convex combination of points~\eqref{eq:lift} with different parameters is never a point~\eqref{eq:lift}.

\begin{lemma}\label{lem:lift}
Let $\ex M_u$ be the set of extreme points of $M_u$. The extreme points of $C$ are the points~\eqref{eq:lift} with $\nu\in\ex M_u$ and $2|z_i|=\dist(\bar x_i,\supp\nu)$ for all $i$. Thus an extreme point determines $u$, $\nu$ and, through $\dist(\cdot,\supp\nu)$ on a dense set, $\supp\nu$.
\end{lemma}
\begin{proof}
The set $\mathcal K$ of the points~\eqref{eq:lift} is compact: if $\nu_k\to\nu$, every ball around a point of $\supp\nu$ has positive $\nu_k$-mass for large $k$, so $\limsup\dist(\bar x_i,\supp\nu_k)\le\dist(\bar x_i,\supp\nu)$. By Milman's theorem~\cite[Proposition~1.5]{Phelps01} $\ex C\subset\mathcal K$. A point of $\mathcal K$ with $2|z_i|<\dist(\bar x_i,\supp\nu)$ for some $i$ is not extreme, since $z_i$ can be moved in both directions. Nor is one with $\nu=\frac12(\nu'+\nu'')$ for distinct $\nu',\nu''\in M_u$: their supports lie in $\supp\nu$, so the point is the midpoint of two points of $\mathcal K$.

Conversely, let a point of $\mathcal K$ of the stated form be the midpoint of two points of $C$. These are barycenters of laws on $\mathcal K$~\cite[Proposition~1.2]{Phelps01}, so the point is the barycenter of a law $\tau$ on $\mathcal K$, and it suffices that $\tau$ is a point mass. By the first two coordinates $u$ has variance zero under $\tau$. So $\tau$-almost all measures lie in $M_u$ and have the barycenter $\nu\in\ex M_u$, hence equal $\nu$~\cite[Proposition~1.4]{Phelps01}. Then each $z_i$ takes its values in an interval $[-b,b]$ and has the mean $b$ or $-b$, so it is constant.
\end{proof}

The set $C$ is determined by its support function $\ell\mapsto\max_C\ell$ on the rational vectors $\ell$ with finitely many nonzero coordinates, which we now compute.

\subsection{The support function as a growth rate}\label{sec:growth}
Consider a family of games as in \cref{sec:family} with a compact set $R_0\subset[-1,1]^l$ of parameters. Let $R\subset R_0$ be the nonempty set of parameters with value zero, $M_u$ the optimal strategies at $u\in R$, and $C$ the set of \cref{lem:lift}; $R$ and the graph of $u\mapsto M_u$ are projections of the closed set of feasible records, hence compact. For a record $\gamma=(u,\nu,\lambda,z)$ let $\hat\gamma$ be the point with the coordinates~\eqref{eq:lift}, and let $\ell$ have finitely many nonzero coordinates. At the feasible records $\ell\cdot\hat\gamma\le\max_C\ell$, and by~\eqref{eq:filter} some $G_{ik}$ is positive at every other record. So we subtract a multiple of $G_{ik}(\gamma)$, with $(i,k)$ chosen by the second player; the records are now the columns.

\begin{proposition}\label{prop:supportgrowth}
For $N\ge1$ and $c=1+\nrm\ell_1$ consider the game with the columns $\gamma$ and the rows $c+\ell\cdot\hat\gamma-N\,G_{ik}(\gamma)$ and $c+\ell\cdot\hat\gamma$. Let $V_N$ be its value and $m_t$ the mass of its flow for a reference law with full support. Then $t^{-1}\log m_t\to V_N$ as $t\to\infty$, and $V_N-c$ decreases to $\max_C\ell$ as $N\to\infty$.
\end{proposition}
\begin{proof}
The records form a compact metric space, $\hat\gamma$ is continuous, and the last row is the uniform limit of the others, so \cref{thm:A} applies. For a law $\Theta$ on records the smallest payoff is $c+\int\ell\cdot\hat\gamma\dd\Theta-N\sup_{i,k}(\int G_{ik}\dd\Theta)_+$, so $V_N$ decreases in $N$. The point mass at a feasible record with the largest $\ell\cdot\hat\gamma$ gives $V_N\ge c+\max_C\ell\ge1$, so case ($+$) occurs and gives the growth rate. An optimal law $\Theta_N$ exists by compactness and satisfies $N\sup_{i,k}(\int G_{ik}\dd\Theta_N)_+\le c+\int\ell\cdot\hat\gamma\dd\Theta_N-V_N\le2\nrm\ell_1$. By~\eqref{eq:filter} its weak limits are carried by the feasible records, so $\lim V_N\le c+\max_C\ell$.
\end{proof}

\subsection{Ratios of moments}
For polynomial rows ratios of moments replace the growth rates and give computable bounds. For a single row $K=\log\Pi$ of the second player the flow without probes is $p_t=\Pi^t$, and between the times $2k-1$ and $2k$ its mass grows by the factor $\int\Pi^{2k}/\int\Pi^{2k-1}\to\max\Pi$. For a polynomial $\Pi$ this factor is rational in the coefficients, and the degree bounds its error.

\begin{lemma}\label{lem:barvinok}
Let $\Pi$ be a polynomial in $v$ variables, of degree at most $e$ in each of them and positive on $[-1,1]^v$. Let $[\,\cdot\,]$ be the mean for the product arcsine law. If $k\ge1$, $\delta\ge0$ and $(2ke+1)^v\le(1+\delta)^{2k}$, then
\[
 [\Pi^{2k}]/[\Pi^{2k-1}]\le\max\Pi\le(1+\delta)\,[\Pi^{2k}]/[\Pi^{2k-1}] .
\]
\end{lemma}
\begin{proof}
We argue as in~\cite[Corollary~2]{Barvinok}. Substitute cosines for the variables. Then $\Pi^k$ is a trigonometric polynomial with at most $(2ke+1)^v$ coefficients, and the Cauchy--Schwarz inequality gives $\max\Pi^{2k}\le(2ke+1)^v[\Pi^{2k}]$. By H\"older's inequality $[\Pi^{2k}]^{1/2k}\le[\Pi^{2k}]/[\Pi^{2k-1}]$. The first inequality follows from $\Pi^{2k}\le(\max\Pi)\,\Pi^{2k-1}$.
\end{proof}

To use the lemma we replace the second player by a penalty, for games whose rows are defined by one symbol. Let $X=[-1,1]$, $x=\cos\theta$ and $\sigma=\mathrm d\theta/\pi$ on $0\le\theta\le\pi$. Let $a=\sum_{|j|\le j_0}a_je^{\rI j\theta}$ have real coefficients $a_j=a_j(u)$ that are polynomials in $u\in[-1,1]^l$ with rational coefficients, and let
\begin{equation}\label{eq:symbolgame}
 K_n=\Re\bigl(a(1-e^{\rI n\theta})\bigr)\text{ for }n\ne0\text{ and }K_\infty=\Re a .
\end{equation}
All rows are polynomials in $x$, and $Y=(\Z\setminus\{0\})\cup\{\infty\}$. Let $\mathcal B\subset[-1,1]^l$ be a closed rational box, let the set $R$ of $u\in\mathcal B$ with value zero be nonempty, and let $C$ be the set of \cref{lem:lift} for the sets $M_u$, $u\in R$, with $f_i=x^i$ and computable rational $\bar x_i$.

\begin{proposition}\label{prop:moments}
Let $\ell$ be a rational vector with finitely many nonzero coordinates. For every $N\ge\max(1,j_0)$ such that $\ell$ has no nonzero coordinate beyond the level $N$, that is, at $\nu f_i$ or $z_i$ with $i>N$, there are computable rational numbers $b_N(\ell)$, each obtained by rational operations from a ratio $[\Pi^{2k}]/[\Pi^{2k-1}]$ for one polynomial $\Pi$ on a cube. They converge to $\max_C\ell$ from above.
\end{proposition}
\begin{proof}
\emph{Level $N$.} We replace $P_\lambda\le0$ by conditions on the integrals against the densities $w_{Nj}=c_{Nj}(1+x)^j(1-x)^{N-j}$, $0\le j\le N$, with $\int w_{Nj}\dd\sigma=1$. They have degree $N$ in $\cos\theta$, so $\int w_{Nj}K_n\dd\sigma=\int w_{Nj}K_\infty\dd\sigma$ for $|n|>N'=N+j_0$. The variables are $u\in\mathcal B$, nodes $x_j\in[-1,1]$ with masses $m_j\in[0,1]$, whose number exceeds by one the largest of $N$ and the degrees of $K_n$, $|n|\le N$, weights $\lambda_n\in[0,1]$ for $0<|n|\le N'$, and $z_i\in[-1,1]$ for $i\le N$. The conditions of level $N$ are $\sum_jm_j=1$, $\sum_jm_jK_n(x_j)\ge0$ for $0<|n|\le N$ and $n=\infty$, $(x_j-\bar x_i)^2\ge4z_i^2$, $\sum_n\lambda_n\le1$, and $\int w_{Nj}P_\lambda\dd\sigma\le0$ for $0\le j\le N$, where $P_\lambda=K_\infty+\sum_n\lambda_n(K_n-K_\infty)$. Let $\xi_N$ be the vector with the coordinates $u$, $|u|^2/l$, $\sum_jm_jx_j^i$ and $z_i$ for $i\le N$, and zero otherwise. Every point~\eqref{eq:lift} comes from a solution with the same first coordinates: by Carath\'eodory's theorem nodes in $\supp\nu$ reproduce the moments of $\nu$ up to the given degree, and the weights of a certificate with $|n|>N'$ can be moved to $n=\infty$.

\emph{Approximate solutions.} Let data for $N\to\infty$ have residuals tending to zero. Along a subsequence $u$, the measures $\sum_jm_j\delta_{x_j}$, the measures $\lambda$ with the rest $1-\sum_n\lambda_n$ of the mass at $\infty$, and all $z_i$ converge; the limits are laws, since the negative part of the rest tends to zero. The limit of $\xi_N$ is a point~\eqref{eq:lift}. The inequalities for fixed $n$ pass to the limit $\nu$, and every point of $\supp\nu$ is a limit of nodes, which gives $2|z_i|\le\dist(\bar x_i,\supp\nu)$. For $N_0\le N$ multiplication by $(\frac{1+x}2+\frac{1-x}2)^{N-N_0}$ shows that $w_{N_0j}$ is a convex combination of the $w_{Ni}$, so the limit $\lambda$ satisfies $\int w_{N_0j}P_\lambda\dd\sigma\le0$ for all $N_0$ and $j$. By Bernstein's theorem nonnegative combinations of the $w_{N_0j}$ approximate all continuous $f\ge0$, so $P_\lambda\le0$. Hence $u\in R$ and $\nu\in M_u$.

\emph{The penalty.} Write every inequality $g\ge0$ of level $N$ as an equation $g=c_g\tau_g^2$ with a new variable $\tau_g\in[-1,1]$ and a rational bound $c_g$ of $g$, and map all variables to $[-1,1]$. Let $\Delta_N$ be the sum of the squares of the residuals of all equations. Compute from absolute values of coefficients a rational bound $\bar c_N\ge2+|\ell\cdot\xi_N|+N\Delta_N$ on the cube, and put $\Pi=\bar c_N+\ell\cdot\xi_N-N\Delta_N$, so that $2\le\Pi\le2\bar c_N$. Choose $k$ by \cref{lem:barvinok} with $\delta=1/(2N\bar c_N)$ and put $b_N(\ell)=[\Pi^{2k}]/[\Pi^{2k-1}]-\bar c_N+1/N$. By the lemma the ratio lies between $\max\Pi-1/N$ and $\max\Pi$, so $b_N(\ell)$ exceeds $\max(\ell\cdot\xi_N-N\Delta_N)$ by at most $1/N$ and is not smaller. Here $k$ is of the order $v\delta^{-1}\log(ve/\delta)$, and the number $v$ of variables grows with $N$.

\emph{The limit.} The exact solutions have $\Delta_N=0$, so $b_N(\ell)\ge\max_C\ell\ge-\nrm\ell_1$. Since $\sum_jm_j\le1+\Delta_N^{1/2}$, we have $|\ell\cdot\xi_N|\le\nrm\ell_1(1+\Delta_N^{1/2})$ everywhere. So at a maximum point of $\ell\cdot\xi_N-N\Delta_N$ one has $N\Delta_N\le\nrm\ell_1(2+\Delta_N^{1/2})$ and $\Delta_N\to0$. By the second step the limit superior of the maxima is at most $\max_C\ell$.
\end{proof}

\subsection{All threshold points}
The heavy-ball game is the game~\eqref{eq:symbolgame} with the parameter $u=(\rho,s/2,d)$. Let $\mathcal Q\subset(0,1)\times(0,2)$ be a closed rational box, and let $\mathcal B$ be given by $(\rho,s)\in\mathcal Q$ and $0\le d\le1$. By \cref{thm:threshold} the value is zero if and only if $d=D_\rho(s)$. So $C$ is the closed convex hull of the points~\eqref{eq:lift} with $u=(\rho,s/2,D_\rho(s))$, $(\rho,s)\in\mathcal Q$, $\nu\in M(D_\rho(s))$, the moments of $\cos\theta$ under $\nu$, and the numbers $z_i$ with $2|z_i|$ at most the distance from the $i$-th rational point of $[-1,1]$ to $\cos(\supp\nu)$.

\begin{theorem}\label{thm:family}
Every extreme point of $C$ determines a point $(\rho,s)\in\mathcal Q$, an extreme optimal strategy $\nu$ at the height $D_\rho(s)$ and the set $\supp\nu$ of its frequencies, and all such triples occur. The support function of $C$ is a limit of growth rates of flows as in \cref{prop:supportgrowth}. At rational vectors it is the limit of the computable upper bounds $b_N$ of \cref{prop:moments}.
\end{theorem}
\begin{proof}
Apply \cref{lem:lift}, \cref{prop:supportgrowth} with $R_0=\mathcal B$, and \cref{prop:moments}.
\end{proof}

The strategies $\nu$ of the theorem without mass at $0$ and $\pi$ are the extreme spectra, as $\spectra(d)$ is a face of $M(d)$, and by \cref{thm:rotations} they determine all rotations there.

\section*{Declarations}

\paragraph{Competing interests} The authors have no competing interests to declare.

\paragraph{Data availability} The figures and their certificates are computed by the Python programs at \url{https://github.com/DmitriiPasechniuk/HeavyBallThreshold}.

\paragraph{Use of AI tools} The authors used the language models Claude Opus 5.5 (Anthropic) and GPT-6.3 Astra (OpenAI) for (i)~checking proof arguments and chains of symbolic transformations, in addition to the authors' own verification, (ii)~discussions of the methods, which led the authors to the route through Barvinok's moment estimates in \cref{lem:barvinok,prop:moments} and to the stopping rule and the growth bound in \cref{thm:A}, (iii)~an assessment of the novelty of the methods and suggestions of known methods that shorten a proof, (iv)~recommendations on places where a result or the order of a proof needs an explanation in prose, (v)~numerical checks and the figures, and (vi)~editing text, notation, typesetting and grammar. The authors take full responsibility for the content of the article.

\end{document}